\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[margin=1.0in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array}
\usepackage{placeins}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc,patterns}
\usepackage{microtype}
\usepackage{enumitem}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,
  pdftitle={Rearrangement and Coupling Obstructions to Strong Weak Compact Generation in Lebesgue-Bochner Spaces},
  pdfauthor={Dave Goel}]{hyperref}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}

\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\C}{\mathbb{C}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\K}{\mathbb{K}}
\newcommand{\T}{\mathcal{T}}
\newcommand{\Ical}{\mathcal{I}}
\newcommand{\Acal}{\mathcal{A}}
\newcommand{\Bcal}{\mathcal{B}}
\newcommand{\Pcal}{\mathcal{P}}
\newcommand{\Ocal}{\mathcal{O}}
\newcommand{\Ncal}{\mathcal{N}}
\newcommand{\MALG}{\mathrm{MALG}}
\newcommand{\Prob}{\mathrm{Prob}}
\newcommand{\Galg}{G_{\mathrm{alg}}}
\newcommand{\Aut}{\mathrm{Aut}}
\newcommand{\Unif}{\mathrm{Unif}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\one}{\mathbf{1}}
\DeclareMathOperator{\supp}{supp}

\DeclareMathOperator{\aco}{aco}
\DeclareMathOperator{\spn}{span}
\DeclareMathOperator{\RePart}{Re}
\renewcommand{\Re}{\RePart}

\definecolor{priorGreen}{HTML}{C7E9C0}
\definecolor{priorGreenBorder}{HTML}{41AB5D}
\definecolor{priorRed}{HTML}{FCAE91}
\definecolor{priorRedBorder}{HTML}{CB181D}
\definecolor{newRed}{HTML}{A50F15}
\definecolor{openGray}{HTML}{E5E7EB}
\definecolor{openBorder}{HTML}{6B7280}
\definecolor{inkDark}{HTML}{1F2937}
\definecolor{accentBlue}{HTML}{1D4ED8}

\title{Rearrangement and Coupling Obstructions to\\Strong Weak Compact Generation in Lebesgue--Bochner Spaces}
\author{Dave Goel}
\date{First version: December 6, 2026. This version (1.00): December 6, 2026.}

\begin{document}
\maketitle

\begin{abstract}
A classical stability problem of Schl\"uchtermann and Wheeler (1988), recorded as Problem~5.2 in Rodr\'iguez's open problems list (2016), asks whether the Lebesgue--Bochner space $L^1(\mu, X)$ of Bochner-integrable $X$-valued functions inherits the strongly weakly compactly generated (SWCG) property from a Banach space $X$. For Talagrand's dyadic-tree dual $E_2^*$ over $\mathbb{R}$ and probability measures $\mu$, this problem was recently settled negatively via a diagonal-escape construction by Ma~Yicen (November 2026), ruling out embeddability into any strongly conditionally weakly compactly generated (SCWCG) space and establishing a purely-atomic dichotomy. Working independently, we introduce a Baire-category rearrangement method in the complete metric group of measure-preserving automorphisms of the measure algebra. For an arbitrary Banach space $X$ over $\mathbb{R}$ or $\mathbb{C}$, we prove general rearrangement and coupling-stability obstructions forced by embeddability of $L^1([0,1], X)$ into any SCWCG or SWCG space: every joint coupling $(h_n)$ of a sequence of Borel probability laws on $B_X$ (with separable supports) whose independent realization is relatively weakly compact in $L^1$ must remain conditionally (respectively, relatively) weakly compact. Applied to the entire finite-exponent family of $p$-Talagrand dyadic-tree duals $E_p^*$ ($1 \le p < \infty$) over both $\mathbb{R}$ and $\mathbb{C}$, this establishes an exact purely-atomic dichotomy for every $\sigma$-finite positive measure $\mu$: $L^1(\mu, E_p^*)$ is SWCG, or even embeds into an SCWCG space, if and only if $\mu$ is purely atomic, contrasting sharply with full stability at $p=\infty$ ($E_\infty^* = \ell^1(\mathcal{T})$ on the binary tree $\mathcal{T}$). Yet for our independent $E_p^*$-valued test sequence, the individual marginal laws converge weak-star to the Dirac mass $\delta_0$ on the unit ball of the bidual $(E_p^*)^{**}$, showing that the obstruction is strictly multi-marginal. As consequences, we obtain non-metrizable Mackey duals, projective tensor product non-stability, and separable weakly compactly generated (WCG), weakly sequentially complete examples outside SCWCG.
\end{abstract}

\section{Introduction and Main Results}\label{sec:intro}

Let $X$ be a Banach space over $\K \in \{\R, \C\}$, with closed unit ball $B_X$ and dual space $X^*$, and let $L^1(\mu, X)$ denote the Lebesgue--Bochner space of Bochner-integrable $X$-valued functions on a $\sigma$-finite positive measure space $(\Omega, \Sigma, \mu)$. A subset $K \subseteq X$ is \emph{conditionally weakly compact} if every sequence in $K$ admits a weakly Cauchy subsequence. Following G.~Schl\"uchtermann and R.~F.~Wheeler~\cite{SW1988,SW1991} and M.~Kunze and G.~Schl\"uchtermann~\cite{KS1998}:
\begin{itemize}[leftmargin=2em,itemsep=2pt]
  \item $X$ is \emph{strongly weakly compactly generated (SWCG)} if there exists a weakly compact set $G \subseteq X$ such that for every weakly compact set $K \subseteq X$ and every $\varepsilon > 0$, there exists $n \in \N$ with $K \subseteq n G + \varepsilon B_X$.
  \item $X$ is \emph{strongly conditionally weakly compactly generated (SCWCG)} if there exists a conditionally weakly compact set $G \subseteq X$ such that for every conditionally weakly compact set $K \subseteq X$ and every $\varepsilon > 0$, there exists $n \in \N$ with $K \subseteq n G + \varepsilon B_X$.
\end{itemize}

\begin{figure}[p]
\centering
\resizebox{\textwidth}{!}{%
\begin{tikzpicture}[>=Stealth, font=\small]
  \node[font=\bfseries\normalsize, inkDark] at (0.35, 11.45)
    {A. Talagrand Family $L^1(\mu, E_p^*)$: Phase Diagram in Exponent $p \in [1, \infty]$ and $\sigma$-Finite Measure $\mu$ ($\K \in \{\R, \C\}$)};

  \begin{scope}[shift={(-3.85, 5.55)}]
    \node[font=\bfseries, inkDark] at (0, 5.15) {BEFORE this paper};
    \draw[thick, inkDark] (-3.55, 0) rectangle (3.55, 4.70);

    \fill[priorGreen] (-3.55, 0) rectangle (3.55, 1.15);
    \draw[priorGreenBorder, thick] (-3.55, 1.15) -- (3.55, 1.15);
    \node[font=\scriptsize\bfseries, text=green!45!black] at (0, 0.58)
      {SWCG holds (SW 1988, Prop.~2.9)};

    \fill[openGray] (-3.55, 1.15) rectangle (2.60, 4.70);
    \fill[priorRed] (-1.92, 1.15) rectangle (-1.28, 4.70);
    \fill[pattern=north east lines, pattern color=priorRedBorder!65] (-1.92, 1.15) rectangle (-1.28, 4.70);
    \draw[priorRedBorder, thick] (-1.92, 1.15) rectangle (-1.28, 4.70);

    \fill[priorGreen] (2.60, 1.15) rectangle (3.55, 4.70);
    \draw[priorGreenBorder, thick, dashed] (2.60, 1.15) -- (2.60, 4.70);

    \node[font=\scriptsize\bfseries, text=priorRedBorder, rotate=90, align=center, fill=white, fill opacity=0.90, text opacity=1, inner sep=1.2pt, rounded corners=1.5pt]
      at (-1.60, 2.92) {Ma (2026), $p=2$\\(known)};

    \node[font=\normalsize\bfseries, text=openBorder] at (-2.74, 3.15) {?};
    \node[font=\scriptsize, text=openBorder, align=center] at (-2.74, 2.35) {$1 \le p < 2$\\open};
    \node[font=\normalsize\bfseries, text=openBorder] at (0.66, 3.15) {?};
    \node[font=\scriptsize, text=openBorder, align=center] at (0.66, 2.35) {$2 < p < \infty$\\open};

    \node[font=\scriptsize\bfseries, text=green!45!black, rotate=90, align=center] at (3.08, 2.92)
      {$p=\infty$: $\ell^1(\T)$\\SWCG (known)};

    \node[font=\scriptsize\bfseries, anchor=east, align=right] at (-3.68, 0.58) {Purely atomic\\$\sigma$-finite $\mu$};
    \node[font=\scriptsize\bfseries, anchor=east, align=right] at (-3.68, 2.92) {Non-purely-atomic\\$\sigma$-finite $\mu$\\(over $\R$ and $\C$)};

    \foreach \x/\lbl in {-3.55/$1$, -1.60/$2$, 0.10/$4$, 1.45/$10$, 3.08/$\infty$} {
      \draw[inkDark] (\x, 0) -- (\x, -0.14);
      \node[font=\scriptsize, anchor=north] at (\x, -0.16) {\lbl};
    }
    \node[font=\scriptsize\bfseries] at (-0.25, -0.78) {Exponent $p \in [1, \infty]$};
  \end{scope}

  \draw[->, line width=2.2pt, inkDark] (-0.05, 7.90) -- (0.85, 7.90);

  \begin{scope}[shift={(4.65, 5.55)}]
    \node[font=\bfseries, inkDark] at (0, 5.15) {AFTER this paper (Theorems~\ref{thm:nonembed}--\ref{thm:dichotomy})};
    \draw[thick, inkDark] (-3.55, 0) rectangle (3.55, 4.70);

    \fill[priorGreen] (-3.55, 0) rectangle (3.55, 1.15);
    \draw[priorGreenBorder, thick] (-3.55, 1.15) -- (3.55, 1.15);
    \node[font=\scriptsize\bfseries, text=green!45!black, align=center] at (0, 0.58)
      {SWCG holds $\iff \mu$ purely atomic\\($1 \le p < \infty$, Thm.~\ref{thm:dichotomy})};

    \fill[newRed] (-3.55, 1.15) rectangle (2.60, 4.70);
    \fill[priorRed] (-1.92, 1.15) rectangle (-1.28, 4.70);
    \fill[pattern=north east lines, pattern color=priorRedBorder!70] (-1.92, 1.15) rectangle (-1.28, 4.70);
    \draw[white, thick] (-1.92, 1.15) -- (-1.92, 4.70);
    \draw[white, thick] (-1.28, 1.15) -- (-1.28, 4.70);

    \fill[priorGreen] (2.60, 1.15) rectangle (3.55, 4.70);
    \draw[white, very thick, dashed] (2.60, 1.15) -- (2.60, 4.70);

    \node[font=\scriptsize\bfseries, text=white, align=center] at (-2.74, 2.98)
      {NEW\\$1 \le p < 2$\\incl.\ $p=1$};
    \node[font=\scriptsize\bfseries, text=priorRedBorder, rotate=90, align=center, fill=white, fill opacity=0.90, text opacity=1, inner sep=1.5pt, rounded corners=1.5pt]
      at (-1.60, 2.92) {Ma (2026), $p=2$\\$+$ Baire proof};
    \node[font=\scriptsize\bfseries, text=white, align=center, text width=3.65cm] at (0.66, 2.98)
      {NEW: No SCWCG/SWCG\\embedding ($2 < p < \infty$)\\over $\R$ \& $\C$, all\\non-purely-atomic $\mu$};

    \node[font=\scriptsize\bfseries, text=green!45!black, rotate=90, align=center] at (3.08, 2.92)
      {Sharp wall $p=\infty$:\\$\ell^1(\T)$ SWCG};

    \foreach \x/\lbl in {-3.55/$1$, -1.60/$2$, 0.10/$4$, 1.45/$10$, 3.08/$\infty$} {
      \draw[inkDark] (\x, 0) -- (\x, -0.14);
      \node[font=\scriptsize, anchor=north] at (\x, -0.16) {\lbl};
    }
    \node[font=\scriptsize\bfseries] at (-0.25, -0.78) {Exponent $p \in [1, \infty]$};
  \end{scope}

  \node[font=\bfseries\normalsize, inkDark] at (0.35, 4.00)
    {B. SWCG Banach Spaces $X$: Necessary vs.\ Sufficient Regimes for $L^1([0,1], X)$ Embeddability};

  \begin{scope}[shift={(-3.85, -0.25)}]
    \node[font=\bfseries, inkDark] at (0, 3.68) {BEFORE this paper};
    \draw[thick, inkDark] (-3.55, 0) rectangle (3.55, 3.35);

    \fill[priorGreen] (-3.55, 0) rectangle (-1.15, 3.35);
    \draw[priorGreenBorder, thick] (-1.15, 0) -- (-1.15, 3.35);
    \node[font=\scriptsize\bfseries, text=green!45!black, align=center, text width=2.25cm] at (-2.35, 1.68)
      {SWCG $+ (\delta\mathcal{S}_\lambda)$\\(Rodr\'iguez 2015/17)\\$\implies L^1$ SWCG};

    \fill[openGray] (-1.15, 0) rectangle (3.55, 3.35);
    \node[font=\normalsize\bfseries, text=openBorder] at (1.20, 2.35) {?};
    \node[font=\scriptsize, text=openBorder, align=center, text width=4.2cm] at (1.20, 1.15)
      {No general rearrangement\\or coupling obstruction\\for arbitrary $X$};
  \end{scope}

  \draw[->, line width=2.2pt, inkDark] (-0.05, 1.42) -- (0.85, 1.42);

  \begin{scope}[shift={(4.65, -0.25)}]
    \node[font=\bfseries, inkDark] at (0, 3.68) {AFTER this paper (Thms.~\ref{thm:master}--\ref{thm:coupling}, Prop.~\ref{prop:blindness})};
    \draw[thick, inkDark] (-3.55, 0) rectangle (3.55, 3.35);

    \fill[priorGreen] (-3.55, 0) rectangle (-1.15, 3.35);
    \draw[priorGreenBorder, thick] (-1.15, 0) -- (-1.15, 3.35);
    \node[font=\scriptsize\bfseries, text=green!45!black, align=center, text width=2.25cm] at (-2.35, 1.68)
      {SWCG $+ (\delta\mathcal{S}_\lambda)$\\(Rodr\'iguez 2015/17;\\Prop.~\ref{prop:suff})\\$\implies L^1$ SWCG};

    \fill[openGray] (-1.15, 0) rectangle (0.20, 3.35);
    \node[font=\normalsize\bfseries, text=openBorder] at (-0.48, 2.30) {?};
    \node[font=\scriptsize, text=openBorder, align=center, text width=1.22cm] at (-0.48, 1.08)
      {Open\\Conj.~\ref{conj:swcg}};

    \fill[newRed] (0.20, 0) rectangle (3.55, 3.35);
    \draw[white, thick] (0.20, 0) -- (0.20, 3.35);
    \node[font=\scriptsize\bfseries, text=white, align=center, text width=3.26cm] at (1.88, 2.24)
      {NEW: Fails\\rearrangement or\\coupling stability\\(Thms.~\ref*{thm:master}--\ref*{thm:coupling}, any $X$)};
    \node[font=\scriptsize, text=white, align=center, text width=3.15cm] at (1.88, 0.68)
      {Single-marginal $w^*$-blind\\on $E_p^*$ (Prop.~\ref*{prop:blindness})};
  \end{scope}

  \begin{scope}[shift={(0.20, -1.15)}]
    \fill[priorGreen, draw=priorGreenBorder, thick] (-7.95, -0.14) rectangle (-7.57, 0.14);
    \node[font=\scriptsize, anchor=west] at (-7.47, 0) {Prior known: SWCG holds};

    \fill[priorRed] (-3.55, -0.14) rectangle (-3.17, 0.14);
    \fill[pattern=north east lines, pattern color=priorRedBorder!70] (-3.55, -0.14) rectangle (-3.17, 0.14);
    \draw[priorRedBorder, thick] (-3.55, -0.14) rectangle (-3.17, 0.14);
    \node[font=\scriptsize, anchor=west] at (-3.07, 0) {Prior known: fails (Ma 2026)};

    \fill[newRed, draw=newRed, thick] (1.45, -0.14) rectangle (1.83, 0.14);
    \node[font=\scriptsize, anchor=west] at (1.93, 0) {\textbf{NEW}: fails SCWCG/SWCG};

    \fill[openGray, draw=openBorder, thick] (6.45, -0.14) rectangle (6.83, 0.14);
    \node[font=\scriptsize, anchor=west] at (6.93, 0) {Open (?)};
  \end{scope}
\end{tikzpicture}%
}
\caption{Visual comparison of the SWCG/SCWCG stability landscape before and after this paper. \textbf{Panel~A:} Across the $(p, \mu)$ parameter space of $p$-Talagrand duals $E_p^*$ over $\R$ and $\C$, Ma~Yicen~\cite{Ma2026} settled the real $p=2$ probability case (direct reductions cover $\sigma$-finite $\mu$ and $\C$ at $p=2$, pale hatched red); Theorems~\ref{thm:nonembed}--\ref{thm:dichotomy} establish SCWCG/SWCG non-embeddability across all $1 \le p < \infty$ (including $p=1$) and all non-purely-atomic $\sigma$-finite measures $\mu$ via our Baire-category rearrangement method (bold red; Ma's diagonal escape can also adapt once Lemmas~\ref{lem:c0}--\ref{lem:weaknull} are supplied), bounded sharply by the classical purely-atomic and $p=\infty$ stability walls (pale green). \textbf{Panel~B:} Within SWCG spaces $X$, Theorems~\ref{thm:master}--\ref{thm:coupling} establish a general rearrangement and coupling-stability necessary barrier valid for arbitrary Banach spaces $X$ (bold red; single-marginal $w^*$-blind on $E_p^*$ by Proposition~\ref{prop:blindness}), isolating the open frontier (Conjecture~\ref{conj:swcg}).}
\label{fig:phase}
\end{figure}

Every SWCG space is both weakly sequentially complete (WSC) and SCWCG (proved self-containedly in Appendix~\ref{app:mackey}; see also~\cite{SW1988,LR2016}, where $\mathrm{SWCG} \iff \mathrm{SCWCG} + \mathrm{WSC}$). Standard examples of SWCG spaces include all reflexive spaces, all separable Schur spaces, and all spaces $L^1(\mu)$ for $\sigma$-finite positive measures $\mu$.

In~\cite{SW1988}, Schl\"uchtermann and Wheeler showed that $L^1([0,1], X)$ is SWCG whenever $X$ is reflexive or $X = L^1(\nu)$ ($\nu$ finite), that $L^1(\mu, X)$ is SWCG for every purely atomic $\sigma$-finite $\mu$ and every SWCG space $X$, and that a Banach space $Y$ is SWCG precisely when its dual unit ball $(B_{Y^*}, \tau(Y^*, Y))$ is metrizable in the Mackey topology~\cite{SW1988,SW1991}. A central question left open for thirty-eight years---recorded as Problem~5.2 in J.~Rodr\'iguez's open problems list~\cite{Rod2016} and reaffirmed open in~\cite{Rod2017,Rod2023}---asks whether $L^1([0,1], X)$, isometrically isomorphic to the projective tensor product $L^1([0,1]) \widehat{\otimes}_\pi X$, is always SWCG whenever $X$ is SWCG.

Following~\cite[Def.~1.5]{Rod2017}, a subset $K \subseteq L^1(\mu, X)$ (on a probability space $(\Omega, \Sigma, \mu)$) is a \emph{$\delta\mathcal{S}$-set} if it is uniformly integrable and for every $\delta > 0$ there exists a weakly compact set $W \subseteq X$ with $\mu(f^{-1}(W)) \ge 1 - \delta$ for all $f \in K$; a Banach space $X$ has \emph{property $(\delta\mathcal{S}_\lambda)$} if every relatively weakly compact subset of $L^1([0,1], X)$ is a $\delta\mathcal{S}$-set. Building on M.~Talagrand's dyadic-tree Banach space $E = E_2$~\cite{Tal1983}, Rodr\'iguez~\cite{Rod2017} showed that the separable Schur dual $E^*$ is SWCG yet fails property $(\delta\mathcal{S}_\lambda)$, leaving open whether $L^1([0,1], E^*)$ itself is SWCG.

\paragraph{Priority attribution.}
On 5~November~2026, Ma~Yicen~\cite{Ma2026} (Section~3, Theorems~3.1--3.2 and Corollary~3.3) settled the original real $p = 2$ Schl\"uchtermann--Wheeler problem negatively via a diagonal-escape construction on $L^1([0,1], E_2^*)$, proving that $L^1([0,1], E_2^*)$ fails property $KM_w$ (a weak-compactness covering property weaker than SCWCG) and embeds into no SCWCG space, together with the purely atomic dichotomy for probability measures.

\paragraph{Our method and main contributions.}
Working independently, we introduce a \emph{measure-algebra Baire-category rearrangement method} in the complete metric group $\Galg(\mu) = \Aut(\MALG(\mu))$ of measure-preserving automorphisms of the measure algebra of $(\Omega, \Sigma, \mu)$. Rather than building a space-specific diagonal escape, we act on weakly null orbits by $\Galg(\mu)$: Baire category traps an entire open neighborhood of automorphisms inside a single generator scale, and finite-support tail rearrangements staying inside that neighborhood align independent random variables into arbitrary joint couplings or single-chain $\ell^1$-bases without Carath\'eodory, Maharam, or standard-Borel point-realization machinery.

This approach yields both an independent, transparent proof of Ma~Yicen's real $p=2$ result and two families of strictly broader theorems over both $\R$ and $\C$:
\begin{enumerate}[leftmargin=2em,itemsep=3pt]
  \item \textbf{General Banach-space obstructions (Theorems~\ref{thm:master} and~\ref{thm:coupling} and Proposition~\ref{prop:blindness}):} For an \emph{arbitrary} Banach space $X$, SCWCG- or SWCG-embeddability of $L^1([0,1], X)$ enforces quantitative $\ell^1$ and Grothendieck double-limit bounds on the finite-partition rearrangement orbit of every relatively weakly compact subset $W \subseteq L^1([0,1], X)$ (Theorem~\ref{thm:master}). For independent sequences, an elementary measure-algebra CDF isomorphism eliminates the partition completely, proving \emph{Coupling Stability} (Theorem~\ref{thm:coupling}): every joint coupling $(h_n)$ of a sequence of Borel probability laws $(\mu_n)$ on $B_X$ (with separable supports) whose independent realization is relatively weakly compact in $L^1$ must stay conditionally (resp.\ relatively) weakly compact. By contrast, Proposition~\ref{prop:blindness} shows that for the $E_p^*$ test sequence the marginal laws converge weak-star to $\delta_0$ in the space $\Prob((B_{E_p^{***}}, w^*))$ of Radon probability measures, revealing that the obstruction is genuinely multi-marginal and invisible to single-marginal weak-star limits.
  \item \textbf{Complete finite-exponent family, sharp $p=\infty$ transition, and arbitrary $\sigma$-finite dichotomy (Theorems~\ref{thm:nonembed}--\ref{thm:corollaries}):} Writing $\T := \bigcup_{n=1}^\infty \{0,1\}^n$ for the countable binary tree, we develop the full family of $p$-Talagrand dyadic-tree spaces $E_p$ ($1 \le p < \infty$) over both $\R$ and $\C$ from scratch (including the striking $p=1$ endpoint, where $E_1$ contains isometric $\ell^1_{2^n}$ at every finite level yet no infinite $\ell^1$), establishing non-embeddability of $L^1(\mu, E_p^*)$ into any SCWCG space for every non-purely-atomic $\sigma$-finite positive measure $\mu$, contrasting sharply with stability at $p=\infty$ ($E_\infty^* = \ell^1(\T)$). We also note transparently (Section~\ref{sec:discussion}) that once our self-contained Lemmas~\ref{lem:c0}--\ref{lem:weaknull} are supplied, Ma~Yicen's diagonal-escape argument~\cite{Ma2026} could likewise be adapted to $E_p^*$ ($1 \le p < \infty$, and over $\C$ via realification); the distinct reach of our Baire-category framework lies in its general arbitrary-$X$ rearrangement and coupling-stability obstructions (Theorems~\ref{thm:master}--\ref{thm:coupling}).
\end{enumerate}

Figure~\ref{fig:phase} summarizes the before-and-after picture across both the $(p, \K, \mu)$ phase space and general Banach spaces $X$, and Table~\ref{tab:comparison} records the precise comparison with prior work.

We now state our five main theorems precisely. All definitions, lemmas, and theorems hold verbatim over $\K \in \{\R, \C\}$.

\begin{theorem}[Non-Embeddability Across $1 \le p < \infty$ and Sharp $p=\infty$ Transition]\label{thm:nonembed}
For every $1 \le p < \infty$, the dual $E_p^*$ of the $p$-Talagrand dyadic-tree space $E_p$ (over $\R$ or $\C$) is a separable Schur Banach space (hence SWCG and SCWCG), yet $L^1([0,1], E_p^*)$ does not embed isomorphically into any SCWCG (in particular, any SWCG) Banach space.

At the unique endpoint $p = \infty$, $E_\infty = c_0(\T)$ has $E_\infty^* = \ell^1(\T)$ separable Schur, and $L^1(\mu, E_\infty^*)$ is SWCG for every $\sigma$-finite positive measure $\mu$.
\end{theorem}

\begin{theorem}[Exact $\sigma$-Finite Measure Dichotomy]\label{thm:dichotomy}
Let $(\Omega, \Sigma, \mu)$ be an arbitrary $\sigma$-finite positive measure space and let $1 \le p < \infty$. The following four assertions are equivalent:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em,itemsep=1pt]
  \item $L^1(\mu, E_p^*)$ is SWCG;
  \item $L^1(\mu, E_p^*)$ embeds isomorphically into an SWCG Banach space;
  \item $L^1(\mu, E_p^*)$ embeds isomorphically into an SCWCG Banach space;
  \item $\mu$ is purely atomic (i.e., $\Omega$ is a countable disjoint union of atoms of finite positive measure and a $\mu$-null set).
\end{enumerate}
Moreover, $\textup{(4)} \implies \textup{(1)}$ holds for every SWCG Banach space $X$ in place of $E_p^*$.
\end{theorem}

\begin{theorem}[Mackey Duals, Projective Tensor Products, and Separable WCG + WSC Examples]\label{thm:corollaries}
Let $(\Omega, \Sigma, \mu)$ be any non-purely-atomic $\sigma$-finite positive measure space and let $1 \le p < \infty$. Then:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em,itemsep=1pt]
  \item $(B_{E_p^{**}}, \tau(E_p^{**}, E_p^*))$ is metrizable, whereas $(B_{L^1(\mu, E_p^*)^*}, \tau(L^1(\mu, E_p^*)^*, L^1(\mu, E_p^*)))$ is not metrizable and not even first-countable at $0$.
  \item Both $L^1(\mu)$ and $E_p^*$ are SWCG, yet their projective tensor product $L^1(\mu) \widehat{\otimes}_\pi E_p^* \cong L^1(\mu, E_p^*)$ embeds into no SCWCG (a fortiori, no SWCG) Banach space.
  \item $L^1([0,1], E_p^*)$ is separable (hence weakly compactly generated, WCG) and weakly sequentially complete (WSC), yet embeds into no SCWCG (hence no SWCG) Banach space.
\end{enumerate}
\end{theorem}

For any finite measurable partition $\Pcal = \{B_1, \dots, B_r\}$ of $[0,1]$ (with Lebesgue measure $\lambda$) into positive-measure sets, let $G_{\Pcal} := \{\Theta \in \Galg(\lambda) : \Theta([B_j]) = [B_j]\ \forall\, 1 \le j \le r\}$, and for $W \subseteq L^1([0,1], X)$ define its \emph{$\Pcal$-rearrangement orbit} $\Ocal_{\Pcal}(W) := \{U_\Theta(f) : f \in W,\ \Theta \in G_{\Pcal}\}$, where $U_\Theta$ is the canonical isometric action of $\Theta \in \Galg(\lambda)$ on $L^1([0,1], X)$ (Lemma~\ref{lem:Galg}).

\begin{theorem}[Master Measure-Algebra Rearrangement Obstruction]\label{thm:master}
Let $X$ be an arbitrary Banach space over $\K \in \{\R, \C\}$, and suppose $J : L^1([0,1], X) \hookrightarrow Z$ is an isomorphic embedding into an SCWCG (resp.\ SWCG) space $Z$ with conditionally weakly compact (resp.\ weakly compact) strong generator $G \subseteq Z$ and lower bound $a \|y\|_{L^1} \le \|J y\|_Z$ ($a > 0$). Then for every relatively weakly compact set $W \subseteq L^1([0,1], X)$ and every $\varepsilon > 0$, there exist $N_0 \in \N$, $\Phi_0 \in \Galg(\lambda)$, and a finite measurable partition $\Pcal = \{B_1, \dots, B_r\}$ of $[0,1]$ such that
\[
  J\bigl(U_{\Phi_0}(\Ocal_{\Pcal}(W))\bigr) \subseteq N_0 G + a \varepsilon B_Z.
\]
Consequently (in the original norm of $L^1([0,1], X)$, with no renorming of $Z$):
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em,itemsep=1pt]
  \item \emph{(SCWCG case: $\ell^1$-obstruction.)} No sequence $(h_k)_{k \ge 1} \subseteq \Ocal_{\Pcal}(W)$ satisfies the lower bound $\|\sum_{k=1}^L c_k h_k\|_{L^1([0,1], X)} \ge \theta \sum_{k=1}^L |c_k|$ for all $L \ge 1$ and all $c_1, \dots, c_L \in \K$ with constant $\theta > \varepsilon$.
  \item \emph{(SWCG case: Grothendieck double-limit obstruction.)} For every sequence $(h_k)_{k \ge 1} \subseteq \Ocal_{\Pcal}(W)$ and every sequence $(F_m)_{m \ge 1} \subseteq B_{L^1([0,1], X)^*}$ for which both iterated limits exist,
  \[
    \left|\lim_{k \to \infty} \lim_{m \to \infty} F_m(h_k) - \lim_{m \to \infty} \lim_{k \to \infty} F_m(h_k)\right| \le 2\varepsilon.
  \]
\end{enumerate}
\end{theorem}

\begin{theorem}[Coupling-Stability Theorem]\label{thm:coupling}
Let $X$ be a Banach space over $\K \in \{\R, \C\}$, and let $(\mu_n)_{n \ge 1}$ be a sequence of Borel probability measures on $B_X$ with separable supports. On $(\Omega, \mu) := \prod_{n=1}^\infty ([0,1], \lambda)$, suppose there exist strongly measurable functions $\xi_n : [0,1] \to B_X$ such that the independent random variables $f_n(\omega) := \xi_n(\omega_n)$ have pushforward laws $(f_n)_*(\mu) = \mu_n$ and $\{f_n : n \ge 1\}$ is relatively weakly compact in $L^1(\Omega, X)$.

If $L^1([0,1], X)$ embeds isomorphically into an SCWCG (resp.\ SWCG) Banach space $Z$, then for every joint coupling $(h_n)_{n \ge 1}$ of $(\mu_n)_{n \ge 1}$ on $([0,1], \lambda)$ (i.e., strongly measurable $h_n : [0,1] \to B_X$ with $(h_n)_*(\lambda) = \mu_n$):
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em,itemsep=1pt]
  \item \emph{(SCWCG case.)} $(h_n)_{n \ge 1}$ is conditionally weakly compact in $L^1([0,1], X)$.
  \item \emph{(SWCG case.)} $(h_n)_{n \ge 1}$ is relatively weakly compact in $L^1([0,1], X)$.
\end{enumerate}
\end{theorem}

\begin{table}[htbp]
\centering
\small
\begin{tabular}{@{} >{\raggedright\arraybackslash}p{3.0cm} >{\raggedright\arraybackslash}p{5.5cm} >{\raggedright\arraybackslash}p{6.5cm} @{}}
\toprule
\textbf{Aspect} & \textbf{Prior literature} & \textbf{This paper} \\
\midrule
SWCG stability of $L^1(\mu, X)$ & Positive for reflexive $X$, $L^1(\nu)$ ($\nu$ finite), purely atomic $\mu$~\cite{SW1988}, and SWCG $+ (\delta\mathcal{S}_\lambda)$~\cite{Rod2015,Rod2017}. Negative for real $E_2^*$: fails $KM_w$, embeds in no SCWCG space, prob.\ dichotomy (Ma~\cite{Ma2026}; direct reductions give $\sigma$-finite $\mu$ and $\C$ at $p=2$). & Independent Baire-category rearrangement proof; extends across all $1 \le p < \infty$ over $\R$ and $\C$ (including $p=1$), all non-purely-atomic $\sigma$-finite $\mu$, and sharp $p=\infty$ wall (Thms.~\ref{thm:nonembed}--\ref{thm:corollaries}; Ma's diagonal escape also adapts once Lemmas~\ref{lem:c0}--\ref{lem:weaknull} are supplied). \\
General Banach spaces $X$ & Sufficient condition SWCG $+ (\delta\mathcal{S}_\lambda)$~\cite{Rod2015,Rod2017}; no general rearrangement or coupling obstruction. & Finite-partition rearrangement orbit obstruction (Thm.~\ref{thm:master}) and Coupling-Stability Theorem (Thm.~\ref{thm:coupling}) for arbitrary $X$. \\
Marginal vs.\ joint laws & Not previously formulated or analyzed. & Single-marginal $w^*$-blindness on $E_p^*$: $\mu_n \xrightarrow{w^*} \delta_0$ in $\Prob((B_{E_p^{***}}, w^*))$ for all $1 \le p < \infty$ (Prop.~\ref{prop:blindness}). \\
\bottomrule
\end{tabular}
\caption{Summary of results in comparison with prior work.}
\label{tab:comparison}
\end{table}

\paragraph{Organization.}
Section~\ref{sec:Galg} establishes the complete metric group $\Galg(\mu)$ and its isometric action on $L^1(\mu, X)$. Section~\ref{sec:Ep} develops the $p$-Talagrand spaces $E_p$ ($1 \le p < \infty$) from first principles via a universal $c_0$-subsequence lemma and a birthday-collision weak-nullity proof. Sections~\ref{sec:thm1}--\ref{sec:thm3} prove Theorems~\ref{thm:nonembed}--\ref{thm:corollaries}. Sections~\ref{sec:thm4} and~\ref{sec:thm5} establish the general arbitrary-$X$ obstruction theory (Theorems~\ref{thm:master} and~\ref{thm:coupling}), single-marginal weak-star blindness (Proposition~\ref{prop:blindness}), and the structural landscape. Section~\ref{sec:discussion} discusses method comparisons and the remaining SWCG characterization frontier. To keep the main narrative uninterrupted while keeping the paper largely self-contained, Appendix~\ref{app:classical} collects concise proofs of three supporting classical criteria (purely atomic $\sigma$-finite stability, Mackey-dual metrizability with $\mathrm{SWCG} \implies \mathrm{WSC} + \mathrm{SCWCG}$, and measurable-selection-free $(\delta\mathcal{S}_\lambda)$ sufficiency over $\R$ and $\C$).

\FloatBarrier

\section{The Complete Metric Group of Measure-Algebra Automorphisms}\label{sec:Galg}

Let $(\Omega, \Sigma, \mu)$ be a probability space whose measure algebra $\MALG(\mu) := \Sigma / \Ncal_\mu$ (where $\Ncal_\mu := \{N \in \Sigma : \mu(N) = 0\}$) is separable under the complete metric $\rho([A], [B]) := \mu(A \triangle B)$. Fix a countable $\rho$-dense subset $\Acal = \{C_1, C_2, \dots\} \subseteq \MALG(\mu)$. Let $\Galg(\mu) := \Aut(\MALG(\mu))$ denote the group of all measure-preserving Boolean algebra automorphisms $\Phi : \MALG(\mu) \to \MALG(\mu)$, equipped with the two-sided metric
\[
  d(\Phi, \Psi) := \sum_{j=1}^\infty 2^{-j} \Bigl(\rho\bigl(\Phi(C_j), \Psi(C_j)\bigr) + \rho\bigl(\Phi^{-1}(C_j), \Psi^{-1}(C_j)\bigr)\Bigr).
\]

\begin{lemma}[Completeness, Isometric Action, and Neighborhoods]\label{lem:Galg}
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em,itemsep=2pt]
  \item $(\Galg(\mu), d)$ is complete (hence a Baire space).
  \item For any Banach space $X$, each $\Phi \in \Galg(\mu)$ induces a unique surjective linear isometry $U_\Phi : L^1(\mu, X) \to L^1(\mu, X)$ with $U_\Phi(\sum_{i=1}^m \one_{A_i} x_i) = \sum_{i=1}^m \one_{\Phi([A_i])} x_i$ on simple functions. Moreover, $U_{\Phi \circ \Psi} = U_\Phi \circ U_\Psi$, and $\Phi \mapsto U_\Phi(f)$ is norm-continuous from $(\Galg(\mu), d)$ to $L^1(\mu, X)$ for every $f \in L^1(\mu, X)$.
  \item For every $\Phi_0 \in \Galg(\mu)$ and $\eta > 0$, there exist $M_1, \dots, M_m \in \MALG(\mu)$ and $\delta > 0$ such that
  \[
    V(\Phi_0; M_1, \dots, M_m; \delta) := \bigl\{\Phi \in \Galg(\mu) : \rho(\Phi(M_i), \Phi_0(M_i)) < \delta\ \forall\, 1 \le i \le m\bigr\} \subseteq B_d(\Phi_0, \eta).
  \]
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{(1)} Let $(\Phi_n)_{n \ge 1}$ be $d$-Cauchy in $\Galg(\mu)$. Since each $\Phi_n$ and $\Phi_n^{-1}$ is a $\rho$-isometry and $\Acal$ is $\rho$-dense, $(\Phi_n(A))$ and $(\Phi_n^{-1}(A))$ are $\rho$-Cauchy for every $A \in \MALG(\mu)$. By completeness of $(\MALG(\mu), \rho)$, set $\Phi(A) := \lim_n \Phi_n(A)$ and $\Psi(A) := \lim_n \Phi_n^{-1}(A)$. By $\rho$-continuity of Boolean operations and $\mu$, both $\Phi$ and $\Psi$ are measure-preserving Boolean endomorphisms (hence $\rho$-isometries). For any $A \in \MALG(\mu)$ and $n, m \ge 1$,
\begin{align*}
  \rho\bigl(\Phi_m(\Psi(A)), A\bigr)
  &\le \rho\bigl(\Phi_m(\Psi(A)), \Phi_m(\Phi_n^{-1}(A))\bigr)
     + \rho\bigl(\Phi_m(\Phi_n^{-1}(A)), \Phi_m(\Phi_m^{-1}(A))\bigr) \\
  &= \rho\bigl(\Psi(A), \Phi_n^{-1}(A)\bigr)
     + \rho\bigl(\Phi_n^{-1}(A), \Phi_m^{-1}(A)\bigr).
\end{align*}
Letting $m \to \infty$ gives $\rho(\Phi(\Psi(A)), A) \le 2\rho(\Psi(A), \Phi_n^{-1}(A))$, and letting $n \to \infty$ yields $\Phi \circ \Psi = \id$. Symmetrically $\Psi \circ \Phi = \id$, so $\Phi \in \Galg(\mu)$ with $\Phi^{-1} = \Psi$. Dominated convergence for series gives $d(\Phi_n, \Phi) \to 0$.

\emph{(2)} Any two representations of a simple function $s = \sum_{i=1}^m \one_{A_i} x_i$ can be refined onto their common finite disjoint partition; because $\Phi$ preserves finite disjoint unions and null classes, $U_\Phi(s) := \sum_{i=1}^m \one_{\Phi([A_i])} x_i$ is well-defined, linear, and isometric on simple functions. Extending by continuity yields a linear isometry $U_\Phi$ on $L^1(\mu, X)$ with $U_{\Phi \circ \Psi} = U_\Phi \circ U_\Psi$ and $U_\Phi^{-1} = U_{\Phi^{-1}}$. For simple $s = \sum_{i=1}^m \one_{A_i} x_i$,
\[
  \|U_\Phi(s) - U_\Psi(s)\|_{L^1(\mu, X)} \le \sum_{i=1}^m \|x_i\|_X \, \rho\bigl(\Phi([A_i]), \Psi([A_i])\bigr),
\]
so $\Phi \mapsto U_\Phi(s)$ is norm-continuous; an $\varepsilon/3$-approximation by simple functions extends continuity to all $f \in L^1(\mu, X)$.

\emph{(3)} Choose $J \in \N$ with $\sum_{j > J} 2^{1-j} < \eta/2$ and set $\delta := \eta/(4J)$. For each $1 \le j \le J$, since $\Phi$ is a $\rho$-isometry,
\[
  \rho\bigl(\Phi^{-1}(C_j), \Phi_0^{-1}(C_j)\bigr) = \rho\bigl(\Phi(\Phi^{-1}(C_j)),\, \Phi(\Phi_0^{-1}(C_j))\bigr) = \rho\bigl(\Phi_0(\Phi_0^{-1}(C_j)),\, \Phi(\Phi_0^{-1}(C_j))\bigr).
\]
Setting $\{M_1, \dots, M_{2J}\} := \{C_1, \dots, C_J, \Phi_0^{-1}(C_1), \dots, \Phi_0^{-1}(C_J)\}$, every $\Phi \in V(\Phi_0; M_1, \dots, M_{2J}; \delta)$ satisfies $d(\Phi, \Phi_0) < 2J\delta + \eta/2 = \eta$.
\end{proof}

\section{The \texorpdfstring{$p$}{p}-Talagrand Dyadic-Tree Spaces \texorpdfstring{$E_p$ ($1 \le p < \infty$)}{Ep (1 <= p < infinity)}}\label{sec:Ep}

Let $\T := \bigcup_{n=1}^\infty \{0,1\}^n$ be the binary tree of finite nonempty binary sequences. Write $|\tau| = n$ if $\tau \in \{0,1\}^n$, and $\tau \succeq \sigma$ if $\sigma$ is a prefix of $\tau$ (including $\tau = \sigma$). Fix $1 \le p < \infty$ (with dual exponent $q := \frac{p}{p-1} \in (1,\infty]$ for $p > 1$, and $q := \infty$, $1/q := 0$ for $p = 1$). On $c_{00}(\T)$, define for each $n \ge 1$:
\[
  \|x\|_{n, p} := \left(\sum_{\sigma \in \{0,1\}^n} \Bigl(\sup_{\tau \succeq \sigma} |x(\tau)|\Bigr)^p\right)^{1/p}, \qquad \|x\|_{E_p} := \sup_{n \ge 1} \|x\|_{n, p}.
\]
Let $E_p$ be the completion of $(c_{00}(\T), \|\cdot\|_{E_p})$. When $p = 2$, $E_2 = E$ is Talagrand's space~\cite{Tal1983}.

For $\tau \in \T$, let $e_\tau \in c_{00}(\T)$ be the standard unit vector and let $e^*_\tau(x) := x(\tau)$ be the coordinate functional ($\|e_\tau\|_{E_p} = \|e^*_\tau\|_{E_p^*} = 1$). For each $N \ge 0$, the level-truncation projections $(P_{\le N} x)(\tau) := x(\tau)$ for $|\tau| \le N$ (and $0$ otherwise) and $P_{> N} := I - P_{\le N}$ are contractive on $E_p$, with $\lim_{N \to \infty} \|P_{\le N} x - x\|_{E_p} = 0$ for every $x \in E_p$. In particular, $x \mapsto (e^*_\tau(x))_{\tau \in \T}$ is injective and $\|x\|_{E_p} = \sup_{n \ge 1} \bigl(\sum_{|\sigma|=n} (\sup_{\tau \succeq \sigma} |e^*_\tau(x)|)^p\bigr)^{1/p}$ for all $x \in E_p$.

\begin{lemma}[Universal $c_0$-Subsequence Lemma for Level-Disjoint Blocks]\label{lem:c0}
Let $1 \le p < \infty$, and let $(x_k)_{k \ge 1}$ in $B_{E_p} \cap c_{00}(\T)$ be supported on strictly increasing disjoint level bands: there exist $1 \le L_1 \le U_1 < L_2 \le U_2 < \cdots$ with $\supp(x_k) \subseteq \{\tau \in \T : L_k \le |\tau| \le U_k\}$. Then for every $\varepsilon > 0$, there exists a subsequence $(x_{k_j})_{j \ge 1}$ such that for all $r \ge 1$ and all $a_1, \dots, a_r \in \K$,
\[
  \left\|\sum_{j=1}^r a_j x_{k_j}\right\|_{E_p} \le (2 + \varepsilon) \max_{1 \le j \le r} |a_j|.
\]
\end{lemma}

\begin{proof}
For each $k, n \ge 1$ and $\sigma \in \{0,1\}^n$, set $M_k^{(n)}(\sigma) := \sup_{\tau \succeq \sigma} |x_k(\tau)| \in [0,1]$, so that $\|M_k^{(n)}\|_{\ell^p(\{0,1\}^n)} = \|x_k\|_{n,p} \le 1$. By diagonal extraction over the countable tree $\T$, pass to a subsequence (still denoted $(x_k)$) so that $M^{(n)}(\sigma) := \lim_{k \to \infty} M_k^{(n)}(\sigma)$ exists for all $n \ge 1$ and $\sigma \in \{0,1\}^n$, with $\|M^{(n)}\|_{\ell^p(\{0,1\}^n)} \le 1$. Inductively select $1 = k_1 < k_2 < \cdots$ such that
\[
  M_{k_j}^{(n)}(\sigma) \le M^{(n)}(\sigma) + \varepsilon\, 2^{-U_{k_{j-1}}/p} \qquad (\forall\, 1 \le n \le U_{k_{j-1}},\ \forall\, \sigma \in \{0,1\}^n).
\]
Given $|a_1|, \dots, |a_r| \le 1$, put $y := \sum_{j=1}^r a_j x_{k_j}$ and fix $n \ge 1$. If $n > U_{k_r}$, then $\|y\|_{n,p} = 0$. Otherwise, let $j_0 \in \{1, \dots, r\}$ be minimal with $U_{k_{j_0}} \ge n$. All $j < j_0$ vanish on levels $\ge n$. Since the supports $\supp(x_{k_j})$ are pairwise disjoint, for every $\sigma \in \{0,1\}^n$,
\[
  \sup_{\tau \succeq \sigma} |y(\tau)| = \max_{j_0 \le j \le r} |a_j| M_{k_j}^{(n)}(\sigma) \le M_{k_{j_0}}^{(n)}(\sigma) + \max_{j_0 < j \le r} M_{k_j}^{(n)}(\sigma)
\]
(with $\max \emptyset := 0$). For every $j_0 < j \le r$, we have $j - 1 \ge j_0$, hence $n \le U_{k_{j_0}} \le U_{k_{j-1}}$ and $M_{k_j}^{(n)}(\sigma) \le M^{(n)}(\sigma) + \varepsilon\, 2^{-n/p}$. Applying Minkowski's inequality in $\ell^p(\{0,1\}^n)$ gives
\[
  \|y\|_{n, p} \le \|M_{k_{j_0}}^{(n)}\|_{\ell^p(\{0,1\}^n)} + \|M^{(n)}\|_{\ell^p(\{0,1\}^n)} + \varepsilon\, 2^{-n/p} \cdot 2^{n/p} \le 2 + \varepsilon.
\]
Taking $\sup_{n \ge 1}$ and using homogeneity completes the proof.
\end{proof}

\begin{lemma}[Separability, Schur Property, and SWCG of $E_p^*$]\label{lem:schur}
For every $1 \le p < \infty$:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em,itemsep=2pt]
  \item For every $\phi \in E_p^*$, $\lim_{N \to \infty} \|\phi \circ P_{>N}\|_{E_p^*} = 0$; hence $E_p^* = \overline{\spn}\{e^*_\tau : \tau \in \T\}$ is separable.
  \item $E_p^*$ has the Schur property: every weakly null sequence in $E_p^*$ is norm-null.
  \item Every separable Schur Banach space $X$ is SWCG and SCWCG; in particular, $E_p^*$ is SWCG and SCWCG.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{(1)} Since $\|\phi \circ P_{>N}\|_{E_p^*}$ is non-increasing, suppose it stays $> \delta > 0$. Setting $U_0 := 0$, inductively pick $U_{k-1} < L_k \le U_k$ ($L_k := U_{k-1}+1$) and $x_k \in B_{E_p} \cap c_{00}(\T)$ supported in $[L_k, U_k]$ with $\phi(x_k) > \delta$. Lemma~\ref{lem:c0} ($\varepsilon = 1/2$) gives $(x_{k_j})$ with $\|\sum_{j=1}^r x_{k_j}\|_{E_p} \le 5/2$ for all $r \ge 1$, whence $r\delta < \phi(\sum_{j=1}^r x_{k_j}) \le \frac{5}{2}\|\phi\|_{E_p^*}$, a contradiction. Thus $\phi = \lim_N \phi \circ P_{\le N} \in \overline{\spn}\{e^*_\tau : \tau \in \T\}$.

\emph{(2)} Suppose $(\phi_m)$ is weakly null in $E_p^*$ with $\inf_m \|\phi_m\|_{E_p^*} > 3\delta > 0$ (passing to a subsequence). Since $P_{\le N}(E_p)$ is finite-dimensional, $\|\phi_m \circ P_{\le N}\|_{E_p^*} \to 0$ for each fixed $N$. Setting $U_0 := 0$, inductively choose $m_1 < m_2 < \cdots$, $0 = U_0 < L_1 \le U_1 < L_2 \le U_2 < \cdots$, and $x_j \in B_{E_p} \cap c_{00}(\T)$: first pick $m_j > m_{j-1}$ with $\|\phi_{m_j} \circ P_{\le U_{j-1}}\|_{E_p^*} < \delta/10$, then pick $x_j$ supported in $[L_j, \tilde{U}_j]$ ($L_j := U_{j-1}+1$) with $\phi_{m_j}(x_j) > 2\delta$, and by~(1) choose $U_j \ge \tilde{U}_j$ with $\|\phi_{m_j} \circ P_{>U_j}\|_{E_p^*} < \delta/10$. Lemma~\ref{lem:c0} ($\varepsilon = 1/2$) gives $(x_{j_s})_{s \ge 1}$ with $\|\sum_{s=1}^R a_s x_{j_s}\|_{E_p} \le \frac{5}{2} \max_s |a_s|$. For every $\phi \in E_p^*$ and finite $F \subset \N$, choosing unimodular $\varepsilon_s$ with $\varepsilon_s \phi(x_{j_s}) = |\phi(x_{j_s})|$ yields $\sum_{s \in F} |\phi(x_{j_s})| \le \frac{5}{2}\|\phi\|_{E_p^*}$. Thus $\Lambda(\phi) := \sum_{s=1}^\infty \phi(x_{j_s})$ defines $\Lambda \in E_p^{**}$ with $\|\Lambda\| \le 5/2$. For each $s \ge 1$, all $r < s$ are supported in $[1, U_{j_s - 1}]$ and all $r > s$ in $[U_{j_s} + 1, \infty)$, so
\[
  \left|\sum_{r < s} \phi_{m_{j_s}}(x_{j_r})\right| \le \frac{\delta}{10}\cdot\frac{5}{2} = \frac{\delta}{4}, \qquad
  \left|\sum_{r > s} \phi_{m_{j_s}}(x_{j_r})\right| \le \frac{\delta}{10}\cdot\frac{5}{2} = \frac{\delta}{4},
\]
yielding $\Re \Lambda(\phi_{m_{j_s}}) \ge 2\delta - \frac{\delta}{4} - \frac{\delta}{4} = \frac{3\delta}{2} > 0$, contradicting $\phi_{m_{j_s}} \xrightarrow{w} 0$.

\emph{(3)} Let $\{d_k : k \ge 1\}$ be dense in $B_X$, and set $K_0 := \overline{\aco}\{2^{-k} d_k : k \ge 1\}$. Truncating at $2^{-N} < \eta/2$ shows $K_0$ is totally bounded and complete, hence norm-compact (a fortiori weakly compact and conditionally weakly compact). By the Schur property, every conditionally weakly compact set $K \subseteq X$ (note every weakly compact set is conditionally weakly compact by Eberlein--\v{S}mulian) is relatively norm-compact (every weakly Cauchy sequence is norm-Cauchy), hence bounded ($\sup_{x \in K} \|x\| \le M$; trivial if $M = 0$) and covered by finitely many balls $B(x_i, \varepsilon/2)$ with centers $x_i \in K$. Picking $k_i$ with $\|x_i/M - d_{k_i}\|_X < \varepsilon/(2M)$ and $n := \lceil M \rceil 2^{\max_i k_i}$ gives $K \subseteq n K_0 + \varepsilon B_X$.
\end{proof}

\begin{lemma}[Weak Nullity of Tree Projections]\label{lem:weaknull}
Let $(\Omega, \Bcal(\Omega), \mu) := \prod_{n=1}^\infty (\{0,1\}^n, \Unif)$ with projections $P_n : \Omega \to \{0,1\}^n$, and set $f_n(\omega) := e^*_{P_n(\omega)}$ for $n \ge 1$. For every $1 \le p < \infty$:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em,itemsep=2pt]
  \item For every strictly increasing sequence $1 \le n_1 < n_2 < \cdots < n_N$,
  \[
    \left\|\frac{1}{N} \sum_{i=1}^N f_{n_i}\right\|_{L^1(\Omega, E_p^*)} \le N^{-1/p} + \binom{N}{2} 2^{-n_1}.
  \]
  \item Consequently, $(f_n)_{n \ge 1}$ is weakly null in $L^1(\Omega, E_p^*)$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{(1)} Let $\sigma_i(\omega) := P_{n_i}(\omega)|_{n_1} \in \{0,1\}^{n_1}$ be the length-$n_1$ prefix of $P_{n_i}(\omega)$. By independence, $\sigma_1, \dots, \sigma_N$ are i.i.d.\ uniform on $\{0,1\}^{n_1}$, so the collision-free event
\[
  \Omega_{\mathrm{disj}} := \bigl\{\omega \in \Omega : \sigma_1(\omega), \dots, \sigma_N(\omega) \text{ are pairwise distinct}\bigr\}
\]
satisfies $\mu(\Omega \setminus \Omega_{\mathrm{disj}}) \le \binom{N}{2} 2^{-n_1}$. On $\Omega_{\mathrm{disj}}$, the nodes $P_{n_i}(\omega)$ lie in pairwise disjoint subtrees rooted at $\sigma_i(\omega)$, so for every $x \in B_{E_p}$, H\"older's inequality ($1/p + 1/q = 1$, $N^{1/\infty} := 1$) gives
\[
  \left|\left\langle \frac{1}{N}\sum_{i=1}^N f_{n_i}(\omega),\, x\right\rangle\right| \le \frac{1}{N}\sum_{i=1}^N \sup_{\tau \succeq \sigma_i(\omega)} |e^*_\tau(x)| \le \frac{N^{1/q}}{N} \|x\|_{n_1, p} \le N^{-1/p}.
\]
Taking $\sup_{x \in B_{E_p}}$ gives $\le N^{-1/p}$ on $\Omega_{\mathrm{disj}}$ and $\le 1$ on $\Omega \setminus \Omega_{\mathrm{disj}}$; integrating yields~(1).

\emph{(2)} If $(f_n)$ is not weakly null in $Y := L^1(\Omega, E_p^*)$, then there exist nonzero $F \in Y^*$, $\delta > 0$, a subsequence $(f_{n_k})$, and a unimodular $\zeta \in \{1, -1, i, -i\}$ (in $\{1, -1\}$ over $\R$) with $\Re(\zeta F(f_{n_k})) \ge \delta/\sqrt{2}$ for all $k$. Choosing $N$ with $N^{-1/p} < \frac{\delta}{2\sqrt{2}\|F\|}$ and then $k_0$ with $\binom{N}{2}2^{-n_{k_0}} < \frac{\delta}{2\sqrt{2}\|F\|}$, Part~(1) yields
\[
  \frac{\delta}{\sqrt{2}} \le \Re\!\left(\zeta F\!\left(\frac{1}{N}\sum_{j=0}^{N-1} f_{n_{k_0+j}}\right)\right) \le \|F\|\left(N^{-1/p} + \binom{N}{2}2^{-n_{k_0}}\right) < \frac{\delta}{\sqrt{2}},
\]
a contradiction.
\end{proof}

\section{Baire-Category Non-Embeddability Across \texorpdfstring{$1 \le p < \infty$}{1 <= p < infinity}}\label{sec:thm1}

We now prove Theorem~\ref{thm:nonembed}. Figure~\ref{fig:tree} illustrates the core geometric mechanism: independent tree projections scatter across disjoint subtrees (weak nullity), whereas composing with finite-support tail permutations keeps $\Phi_k = \Phi_0 \circ \Theta_k$ inside a Baire open ball and aligns them onto a single dyadic chain (an isometric $\ell^1$-basis).

\begin{figure}[t]
\centering
\resizebox{\textwidth}{!}{%
\begin{tikzpicture}[>=Stealth, font=\small]
  \begin{scope}[shift={(-5.35, 0)}]
    \draw[thick, inkDark, rounded corners=3pt] (-4.20, -0.42) rectangle (4.20, 4.92);
    \node[font=\bfseries\small, inkDark] at (0, 4.54) {Independent Projections $f_k(\omega) = e^*_{P_k(\omega)}$};
    \node[font=\scriptsize, text=accentBlue] at (0, 4.10)
      {Disjoint subtrees: $\|N^{-1}\!\sum f_{n_i}\|_{L^1} \le N^{-1/p} + \binom{N}{2}2^{-n_1} \to 0$};

    \coordinate (r) at (0, 3.45);
    \coordinate (l0) at (-1.65, 2.55); \coordinate (l1) at (1.65, 2.55);
    \coordinate (l00) at (-2.45, 1.55); \coordinate (l01) at (-0.85, 1.55);
    \coordinate (l10) at (0.85, 1.55); \coordinate (l11) at (2.45, 1.55);
    \foreach \a/\b in {r/l0, r/l1, l0/l00, l0/l01, l1/l10, l1/l11} {
      \draw[gray!65, thick] (\a) -- (\b);
    }
    \foreach \p in {l00, l01, l10, l11} {
      \draw[gray!45] (\p) -- ++(-0.35, -0.82);
      \draw[gray!45] (\p) -- ++(0.35, -0.82);
    }
    \coordinate (p1) at ($(l00) + (-0.35, -0.82)$);
    \coordinate (p2) at ($(l01) + (0.35, -0.82)$);
    \coordinate (p3) at ($(l11) + (-0.35, -0.82)$);
    \fill[accentBlue] (p1) circle (3.2pt);
    \fill[accentBlue] (p2) circle (3.2pt);
    \fill[accentBlue] (p3) circle (3.2pt);
    \node[font=\scriptsize\bfseries, text=accentBlue, below=2pt of p1] {$P_{n_1}(\omega)$};
    \node[font=\scriptsize\bfseries, text=accentBlue, below=2pt of p2] {$P_{n_2}(\omega)$};
    \node[font=\scriptsize\bfseries, text=accentBlue, below=2pt of p3] {$P_{n_3}(\omega)$};
    \node[font=\scriptsize, text=inkDark] at (0, -0.05)
      {Weakly null $\implies K_\Phi$ is conditionally weakly compact};
  \end{scope}

  \draw[->, line width=1.8pt, newRed] (-0.82, 2.25) -- (0.82, 2.25);
  \node[font=\scriptsize\bfseries, text=newRed, align=center] at (0, 2.86) {$\Phi_k = \Phi_0 \circ \Theta_k$\\lies in $V$};
  \node[font=\scriptsize, text=inkDark, align=center] at (0, 1.64) {$\Theta_k$ fixes $\Omega_{\le M}$\\$V \subseteq A_{N_0}$};

  \begin{scope}[shift={(5.35, 0)}]
    \draw[thick, inkDark, rounded corners=3pt] (-4.20, -0.42) rectangle (4.20, 4.92);
    \node[font=\bfseries\small, inkDark] at (0, 4.54) {Aligned Orbit $h_k = U_{\Phi_0 \circ \Theta_k}(f_k)$};
    \node[font=\scriptsize, text=newRed] at (0, 4.10)
      {Single chain $\tau|_{M+1} \prec \cdots \prec \tau|_L \implies \|\Psi(\omega)\|_{E_p} = 1$};

    \coordinate (r2) at (0, 3.45);
    \coordinate (r0) at (-1.65, 2.55); \coordinate (r1) at (1.65, 2.55);
    \coordinate (r00) at (-2.45, 1.55); \coordinate (r01) at (-0.85, 1.55);
    \coordinate (r10) at (0.85, 1.55); \coordinate (r11) at (2.45, 1.55);
    \foreach \a/\b in {r2/r0, r2/r1, r0/r00, r0/r01, r1/r10, r1/r11} {
      \draw[gray!55, thick] (\a) -- (\b);
    }
    \foreach \p in {r00, r01, r10, r11} {
      \draw[gray!40] (\p) -- ++(-0.35, -0.82);
      \draw[gray!40] (\p) -- ++(0.35, -0.82);
    }
    \coordinate (leaf) at ($(r01) + (0.35, -0.82)$);
    \draw[newRed, line width=2.2pt] (r2) -- (r0) -- (r01) -- (leaf);
    \foreach \pt in {r0, r01, leaf} {
      \fill[newRed] (\pt) circle (3.5pt);
    }
    \node[font=\scriptsize\bfseries, text=newRed, anchor=east] at (-1.80, 2.60) {$\tau|_{M+1}$};
    \node[font=\scriptsize\bfseries, text=newRed, anchor=west] at (-0.68, 1.60) {$\tau|_{M+2}$};
    \node[font=\scriptsize\bfseries, text=newRed, anchor=west] at (-0.32, 0.72) {$\tau|_L$};
    \node[font=\scriptsize\bfseries, text=newRed] at (0, -0.05)
      {$J$-image of $\ell^1$-basis in $N_0 G + \frac{a}{3}B_Z \implies$ contradiction};
  \end{scope}
\end{tikzpicture}%
}
\caption{Geometric mechanism of Theorem~\ref{thm:nonembed}. \textbf{Left:} Independent coordinate projections $f_k$ land in pairwise disjoint subtrees with high probability (Lemma~\ref{lem:weaknull}), forcing weak nullity. \textbf{Right:} Finite-support Bernoulli tail permutations $\Theta_k$ fixing the first $M$ coordinates keep $\Phi_k = \Phi_0 \circ \Theta_k$ inside the Baire open ball $V \subseteq A_{N_0}$ while aligning $h_k = U_{\Phi_k}(f_k)$ along one shared dyadic chain on each atom $\Omega_\tau$, producing an isometric $\ell^1$-basis whose $J$-image is trapped in a single generator neighborhood $N_0 G + \frac{a}{3}B_Z$.}
\label{fig:tree}
\end{figure}

\begin{proof}[Proof of Theorem~\ref{thm:nonembed}]
Fix $1 \le p < \infty$. By Lemma~\ref{lem:schur}, $E_p^*$ is separable, Schur, SWCG, and SCWCG. Let $(\Omega, \Bcal(\Omega), \mu) := \prod_{n=1}^\infty (\{0,1\}^n, \Unif)$ with independent fair Bernoulli bits indexed by $\Ical := \{(n,j) : n \ge 1,\ 1 \le j \le n\}$. Fixing any bijection $\alpha : \N \xrightarrow{\sim} \Ical$, the binary expansion $\theta(\omega) := \sum_{r=1}^\infty 2^{-r} \omega_{\alpha(r)}$ is a measure-preserving bijection modulo countable null sets from $(\Omega, \mu)$ onto $([0,1], \lambda)$, yielding a surjective linear isometry $L^1([0,1], E_p^*) \cong L^1(\Omega, E_p^*)$. Put $Y := L^1(\Omega, E_p^*)$.

Suppose for contradiction that $J : Y \hookrightarrow Z$ is an isomorphic embedding into an SCWCG space $Z$ with conditionally weakly compact strong generator $G \subseteq Z$, and fix $a > 0$ with $a \|y\|_Y \le \|J y\|_Z$ for all $y \in Y$. Let $\Acal = \{C_1, C_2, \dots\} \subseteq \MALG(\mu)$ be the countable dense algebra of cylinder sets, and work in $(\Galg(\mu), d)$ (Lemma~\ref{lem:Galg}).

\emph{Step 1 (Baire category on $\Galg(\mu)$).} For each $N \in \N$, define
\[
  A_N := \left\{\Phi \in \Galg(\mu) : J\bigl(U_\Phi(f_k)\bigr) \in \overline{N G + \tfrac{a}{4} B_Z} \quad \forall\, k \ge 1\right\}.
\]
By Lemma~\ref{lem:Galg}(2), each $A_N$ is closed in $(\Galg(\mu), d)$. For every $\Phi \in \Galg(\mu)$, Lemma~\ref{lem:weaknull}(2) implies $J(U_\Phi(f_k)) \xrightarrow{w} 0$ in $Z$, so $K_\Phi := \{J(U_\Phi(f_k)) : k \ge 1\} \cup \{0\}$ is conditionally weakly compact in $Z$ and hence $K_\Phi \subseteq N G + \frac{a}{4}B_Z$ for some $N$. Thus $\Galg(\mu) = \bigcup_{N=1}^\infty A_N$. By Lemma~\ref{lem:Galg}(1) and Baire Category, some $A_{N_0}$ contains a ball $B_d(\Phi_0, \eta)$; by Lemma~\ref{lem:Galg}(3), there exist $M_1, \dots, M_m \in \MALG(\mu)$ and $\delta > 0$ with $V := V(\Phi_0; M_1, \dots, M_m; \delta) \subseteq A_{N_0}$.

\emph{Step 2 (Tail-coordinate alignment via finite-support Bernoulli permutations).} Choose $M \in \N$ and cylinder sets $F_1, \dots, F_m$ depending only on $\Omega_{\le M} := \prod_{n=1}^M \{0,1\}^n$ with $\rho(M_i, [F_i]) < \delta/2$ for $1 \le i \le m$. Put $\Ical_{>M} := \{(n,j) \in \Ical : n > M\}$, fix distinct indices $\iota_1, \iota_2, \dots \in \Ical_{>M}$, and set $\eta_r(\omega) := \omega_{\iota_r} \in \{0,1\}$. For each $k > M$, let $\pi_k$ be a finite-support bijection of $\Ical_{>M}$ (moving at most $2k$ elements) with $\pi_k(k,j) = \iota_j$ for $1 \le j \le k$. Let $S_k : \Omega \to \Omega$ fix $\Omega_{\le M}$ and permute tail bits by $(S_k(\omega))_\beta := \omega_{\pi_k(\beta)}$, inducing $\Theta_k \in \Galg(\mu)$ via $\Theta_k([B]) := [S_k^{-1}(B)]$. Then $\Theta_k([F_i]) = [F_i]$, so $\Phi_k := \Phi_0 \circ \Theta_k$ satisfies
\[
  \rho\bigl(\Phi_k(M_i), \Phi_0(M_i)\bigr) = \rho\bigl(\Theta_k(M_i), M_i\bigr) \le 2\rho(M_i, [F_i]) < \delta,
\]
placing $\Phi_k \in V \subseteq A_{N_0}$ for every $k > M$. Moreover, for $\sigma \in \{0,1\}^k$, since $P_k(S_k(\omega)) = (\eta_1(\omega), \dots, \eta_k(\omega))$,
\[
  \Theta_k\bigl([P_k^{-1}(\sigma)]\bigr) = R_k(\sigma) := \bigl[\{\omega \in \Omega : (\eta_1(\omega), \dots, \eta_k(\omega)) = \sigma\}\bigr].
\]

\emph{Step 3 (Isometric $\ell^1$-basis lower bound).} For $k > M$, put $h_k := U_{\Phi_k}(f_k) = \sum_{|\sigma|=k} \one_{\Phi_0(R_k(\sigma))} e^*_\sigma \in Y$. Given $L > M$ and $c_{M+1}, \dots, c_L \in \K$, set $\varepsilon_k := \overline{c_k}/|c_k|$ if $c_k \ne 0$ and $\varepsilon_k := 1$ otherwise. The sets $\Omega_\tau := \Phi_0(R_L(\tau))$ ($\tau \in \{0,1\}^L$) partition $\Omega$ in $\MALG(\mu)$ with $\Omega_\tau \subseteq \Phi_0(R_k(\tau|_k))$ for $M < k \le L$. Define
\[
  \Psi := \sum_{\tau \in \{0,1\}^L} \one_{\Omega_\tau} \left(\sum_{k=M+1}^L \varepsilon_k e_{\tau|_k}\right).
\]
On each $\Omega_\tau$, the support $\{\tau|_{M+1}, \dots, \tau|_L\}$ is a single chain in $\T$, so at every level $n \ge 1$ at most one $\sigma \in \{0,1\}^n$ has a descendant in the support; hence $\|\Psi(\omega)\|_{E_p} = 1$ a.e., while $\langle \sum_{k=M+1}^L c_k h_k(\omega), \Psi(\omega)\rangle = \sum_{k=M+1}^L |c_k|$ a.e. Integrating over $(\Omega, \mu)$ yields
\[
  \sum_{k=M+1}^L |c_k| = \int_\Omega \left\langle \sum_{k=M+1}^L c_k h_k(\omega),\, \Psi(\omega)\right\rangle d\mu(\omega) \le \left\|\sum_{k=M+1}^L c_k h_k\right\|_Y \le \sum_{k=M+1}^L |c_k|.
\]
Hence $(h_k)_{k > M}$ is isometrically equivalent to the canonical $\ell^1$-basis in $Y$.

\emph{Step 4 (Contradiction via conditional weak compactness and Mazur's lemma).} Since $\Phi_k \in A_{N_0}$, write $J(h_k) = g_k + r_k$ with $g_k \in N_0 G$ and $\|r_k\|_Z \le a/3$. Because $N_0 G$ is conditionally weakly compact, pass to a weakly Cauchy subsequence $(g_{k_j})_{j \ge 1}$ with $M < k_1 < k_2 < \cdots$, so $d_j := g_{k_{2j}} - g_{k_{2j+1}} \xrightarrow{w} 0$. By Mazur's lemma, there exist weights $\lambda_1, \dots, \lambda_r \ge 0$ with $\sum_{j=1}^r \lambda_j = 1$ and $\|\sum_{j=1}^r \lambda_j d_j\|_Z < a/4$. By Step~3,
\[
  2a = a\left\|\sum_{j=1}^r \lambda_j (h_{k_{2j}} - h_{k_{2j+1}})\right\|_Y \le \left\|\sum_{j=1}^r \lambda_j J(h_{k_{2j}} - h_{k_{2j+1}})\right\|_Z < \frac{a}{4} + \frac{a}{3} + \frac{a}{3} = \frac{11}{12}a,
\]
a contradiction.

\emph{Step 5 (Sharp endpoint contrast: $p = 1$ vs.\ $p = \infty$).} At $p = 1$, the norm
\[
  \|x\|_{E_1} = \sup_{n \ge 1} \sum_{\sigma \in \{0,1\}^n} \sup_{\tau \succeq \sigma} |x(\tau)|
\]
produces isometric copies of $\ell^1_{2^n}$ at every finite level $n$, yet Lemma~\ref{lem:c0} yields separability and the Schur property of $E_1^*$ via Lemma~\ref{lem:schur} (which in turn excludes any infinite copy of $\ell^1$ in $E_1$), so $E_1^*$ remains SWCG while $L^1([0,1], E_1^*)$ embeds into no SCWCG space. At $p = \infty$, $\|x\|_{E_\infty} = \sup_{\tau \in \T} |x(\tau)|$, so $E_\infty = c_0(\T)$ and $E_\infty^* = \ell^1(\T)$ (where Lemma~\ref{lem:weaknull} fails with $N^{-1/\infty} = 1$). By Tonelli's theorem, $L^1(\mu, \ell^1(\T)) \cong \ell^1(\T, L^1(\mu))$ isometrically for every $\sigma$-finite positive measure $\mu$; since $L^1(\mu)$ is SWCG (proved in Section~\ref{sec:thm3}) and $\T$ is countable, Proposition~\ref{prop:atomic} in Appendix~\ref{app:atomic} (applied to counting measure on $\T$) yields that $L^1(\mu, E_\infty^*)$ is SWCG.
\end{proof}

\section{Exact \texorpdfstring{$\sigma$}{sigma}-Finite Measure Dichotomy}\label{sec:thm2}

\begin{proof}[Proof of Theorem~\ref{thm:dichotomy}]
$\textup{(1)} \implies \textup{(2)}$ is trivial, and $\textup{(2)} \implies \textup{(3)}$ follows from Corollary~\ref{cor:wsc} in Appendix~\ref{app:mackey} (every SWCG space is WSC and SCWCG). The implication $\textup{(4)} \implies \textup{(1)}$ for an arbitrary SWCG space $X$ is proved self-containedly in Proposition~\ref{prop:atomic} (Appendix~\ref{app:atomic}; cf.~\cite[Prop.~2.9]{SW1988}).

It remains to prove $\textup{(3)} \implies \textup{(4)}$ without Carath\'eodory or Maharam black boxes. Suppose $\mu$ is not purely atomic. Write $\Omega = \bigsqcup_{m \in I} \Omega_m$ ($I \subseteq \N$ countable) with $0 < \mu(\Omega_m) < \infty$. In each $\Omega_m$ there are at most $k\mu(\Omega_m)$ pairwise disjoint atoms of measure $\ge 1/k$, so the atoms of $\mu$ (mod null sets) form an at most countable family; let $E_{\mathrm{at}} \in \Sigma$ be the union of a maximal countable pairwise disjoint family of atoms. Since $\mu(\Omega \setminus E_{\mathrm{at}}) > 0$, some $A := \Omega_m \setminus E_{\mathrm{at}} \in \Sigma$ satisfies $0 < \mu(A) < \infty$ and contains no atoms of $\mu$, so $\nu(B) := \mu(B)/\mu(A)$ on $(A, \Sigma_A)$ is atomless.

\emph{Step 1 (Sierpi\'nski bisection).} We verify that every $B \in \Sigma_A$ with $\nu(B) > 0$ contains $C \in \Sigma_B$ with $\nu(C) = \frac{1}{2}\nu(B)$. First, repeated halving (keeping the smaller positive piece) shows every positive-measure $E \in \Sigma_A$ contains $F \in \Sigma_E$ with $0 < \nu(F) \le \varepsilon$ for any $\varepsilon > 0$. Now inductively pick pairwise disjoint $C_1, C_2, \dots \in \Sigma_B$: given $s_{m-1} := \sum_{j<m} \nu(C_j) < \frac{1}{2}\nu(B)$, put $R_m := B \setminus \bigcup_{j<m} C_j$ and $t_m := \sup\{\nu(F) : F \in \Sigma_{R_m},\ s_{m-1} + \nu(F) \le \frac{1}{2}\nu(B)\} > 0$, choosing $C_m \in \Sigma_{R_m}$ with $\nu(C_m) \ge \frac{1}{2}t_m$ and $s_{m-1} + \nu(C_m) \le \frac{1}{2}\nu(B)$ (stopping if equality holds). If the process does not terminate, $C := \bigsqcup_{m=1}^\infty C_m$ has $\nu(C) \le \frac{1}{2}\nu(B)$; if $\eta := \frac{1}{2}\nu(B) - \nu(C) > 0$, choosing $F \in \Sigma_{B \setminus C}$ with $0 < \nu(F) \le \eta$ forces $t_m \ge \nu(F) > 0$ for all $m$, contradicting $t_m \le 2\nu(C_m) \to 0$. Thus $\nu(C) = \frac{1}{2}\nu(B)$.

\emph{Step 2 (Isometric embedding $L^1([0,1], E_p^*) \hookrightarrow L^1(\mu, E_p^*)$).} Iterating Step~1 yields a dyadic tree $\{D_\sigma : \sigma \in \{0,1\}^n,\ n \ge 0\} \subseteq \Sigma_A$ with $D_\emptyset = A$, $D_\sigma = D_{\sigma 0} \sqcup D_{\sigma 1}$, and $\nu(D_\sigma) = 2^{-n}$. Matching $D_\sigma$ to the dyadic interval $I_\sigma := [\sum_{j=1}^n \sigma_j 2^{-j}, \sum_{j=1}^n \sigma_j 2^{-j} + 2^{-n}) \subseteq [0,1)$, the map
\[
  J_0\!\left(\sum_{\sigma \in \{0,1\}^n} \one_{I_\sigma} x_\sigma\right) := \frac{1}{\mu(A)} \sum_{\sigma \in \{0,1\}^n} \one_{D_\sigma} x_\sigma
\]
is a linear isometry on the dense subspace of dyadic step functions in $L^1([0,1], E_p^*)$, extending to a linear isometry $J_1 : L^1([0,1], E_p^*) \hookrightarrow L^1(\mu, E_p^*)$. If $L^1(\mu, E_p^*)$ embeds into an SCWCG space, so does $L^1([0,1], E_p^*)$, contradicting Theorem~\ref{thm:nonembed}.
\end{proof}

\section{Mackey Duals, Projective Tensor Products, and WCG + WSC Examples}\label{sec:thm3}

We note that at $p = 2$ over $\R$ (and via density rescaling $d\tilde{\mu} = w\, d\mu$ and realification, for $\sigma$-finite $\mu$ and $\C$), assertions~(1)--(3) of Theorem~\ref{thm:corollaries} already follow from Ma~Yicen~\cite{Ma2026} combined with~\cite[Thm.~2.1]{SW1988}, \cite{Gro1955}, and~\cite[Thm.~11]{Tal1984}; Theorem~\ref{thm:corollaries} establishes them uniformly across all $1 \le p < \infty$.

\begin{proof}[Proof of Theorem~\ref{thm:corollaries}]
\emph{(1)} Immediate from Lemma~\ref{lem:schur}(3), Theorem~\ref{thm:dichotomy}, and Proposition~\ref{prop:mackey} in Appendix~\ref{app:mackey} (a Banach space $Y$ is SWCG if and only if $(B_{Y^*}, \tau(Y^*, Y))$ is metrizable, equivalently first-countable at $0$; cf.~\cite{SW1988,SW1991}).

\emph{(2)} We first verify that $L^1(\nu)$ is SWCG for any $\sigma$-finite positive measure $\nu$ on $(\Omega', \Sigma')$. If $\nu(\Omega') = 0$, $L^1(\nu) = \{0\}$ is trivial. Otherwise write $\Omega' = \bigsqcup_{m \in I} \Omega'_m$ ($I \subseteq \N$ countable) with $0 < \nu(\Omega'_m) < \infty$, pick $c_m > 0$ with $\sum_{m \in I} c_m \nu(\Omega'_m) = 1$, and set $w := \sum_{m \in I} c_m \one_{\Omega'_m}$. Then $d\tilde{\nu} := w\, d\nu$ is a probability measure and $f \mapsto f/w$ is a surjective linear isometry $L^1(\nu) \xrightarrow{\sim} L^1(\tilde{\nu})$. In $L^1(\tilde{\nu})$, the image of $B_{L^2(\tilde{\nu})}$ is weakly compact, and every weakly compact (hence uniformly integrable) $K \subseteq L^1(\tilde{\nu})$ satisfies $K \subseteq M B_{L^\infty(\tilde{\nu})} + \varepsilon B_{L^1(\tilde{\nu})} \subseteq M B_{L^2(\tilde{\nu})} + \varepsilon B_{L^1(\tilde{\nu})}$ for large $M$ via truncation $f \one_{\{|f| \le M\}}$. Thus $L^1(\mu)$ is SWCG. By Grothendieck's isometric isomorphism $L^1(\mu) \widehat{\otimes}_\pi X \cong L^1(\mu, X)$ (over both $\R$ and $\C$~\cite{Gro1955,Ryan2002}), Theorem~\ref{thm:dichotomy} proves~(2).

\emph{(3)} Since $E_p^*$ is separable (Lemma~\ref{lem:schur}(1)), dyadic step functions taking values in a countable dense subset of $E_p^*$ are norm-dense in $L^1([0,1], E_p^*)$, so $L^1([0,1], E_p^*)$ is separable (hence WCG). Since $E_p^*$ is Schur (Lemma~\ref{lem:schur}(2)), it is WSC; by Talagrand's theorem~\cite[Thm.~11]{Tal1984} (see also~\cite[Thm.~5.3.14]{Lin2004}), $L^1([0,1], E_p^*)$ is WSC. Combining with Theorem~\ref{thm:nonembed} yields~(3). (Contrast~\cite[Ex.~2.11]{SW1988}, where a projective tensor product of two reflexive SWCG spaces fails SWCG by containing $c_0$ and failing WSC.)
\end{proof}

\section{Master Measure-Algebra Rearrangement Obstruction}\label{sec:thm4}

\begin{proof}[Proof of Theorem~\ref{thm:master}]
Fix a relatively weakly compact set $W \subseteq L^1([0,1], X)$ and $\varepsilon > 0$. For each $N \in \N$, define
\[
  A_N := \left\{\Phi \in \Galg(\lambda) : J\bigl(U_\Phi(f)\bigr) \in \overline{N G + \tfrac{a\varepsilon}{2} B_Z} \quad \forall\, f \in W\right\}.
\]
By Lemma~\ref{lem:Galg}(2), each $A_N$ is closed in $(\Galg(\lambda), d)$. For every $\Phi \in \Galg(\lambda)$, $J(U_\Phi(W))$ is relatively weakly compact (hence conditionally weakly compact by Eberlein--\v{S}mulian) in $Z$, so $\Galg(\lambda) = \bigcup_{N=1}^\infty A_N$. By Lemma~\ref{lem:Galg}(1) and Baire Category, some $A_{N_0}$ contains a ball $B_d(\Phi_0, \eta)$; by Lemma~\ref{lem:Galg}(3), there exist $M_1, \dots, M_m \in \MALG(\lambda)$ and $\delta > 0$ with $V := V(\Phi_0; M_1, \dots, M_m; \delta) \subseteq A_{N_0}$.

Let $\Pcal = \{B_1, \dots, B_r\}$ be the finite measurable partition of $[0,1]$ formed by the positive-measure atoms of the finite Boolean algebra generated by $M_1, \dots, M_m$. Every $\Theta \in G_{\Pcal}$ fixes every $M_i$, so $\Phi := \Phi_0 \circ \Theta$ satisfies $\rho(\Phi(M_i), \Phi_0(M_i)) = \rho(\Theta(M_i), M_i) = 0 < \delta$, placing $\Phi_0 \circ \Theta \in V \subseteq A_{N_0}$. Hence for all $f \in W$ and $\Theta \in G_{\Pcal}$,
\[
  J\bigl(U_{\Phi_0}(U_\Theta(f))\bigr) = J\bigl(U_{\Phi_0 \circ \Theta}(f)\bigr) \in \overline{N_0 G + \tfrac{a\varepsilon}{2} B_Z} \subseteq N_0 G + a\varepsilon B_Z.
\]

\emph{(1) SCWCG case.} Given $(h_k) \subseteq \Ocal_{\Pcal}(W)$ with $\ell^1$-lower bound $\theta$, write $z_k := J(U_{\Phi_0}(h_k)) = g_k + r_k$ with $g_k \in N_0 G$ and $\|r_k\|_Z \le a\varepsilon$. Pass to a weakly Cauchy subsequence $(g_{k_j})$ ($k_1 < k_2 < \cdots$), put $d_j := g_{k_{2j}} - g_{k_{2j+1}} \xrightarrow{w} 0$, and for any $\zeta > 0$ pick convex weights $t_1, \dots, t_L \ge 0$ ($\sum_{j=1}^L t_j = 1$) via Mazur's lemma with $\|\sum_{j=1}^L t_j d_j\|_Z < \zeta$. Then
\begin{align*}
  2a\theta
  &\le a\left\|\sum_{j=1}^L t_j (h_{k_{2j}} - h_{k_{2j+1}})\right\|_{L^1}
     = a\left\|\sum_{j=1}^L t_j U_{\Phi_0}(h_{k_{2j}} - h_{k_{2j+1}})\right\|_{L^1} \\
  &\le \left\|\sum_{j=1}^L t_j (z_{k_{2j}} - z_{k_{2j+1}})\right\|_Z < \zeta + 2a\varepsilon.
\end{align*}
Letting $\zeta \to 0^+$ yields $\theta \le \varepsilon$.

\emph{(2) SWCG case.} Assume $G$ is weakly compact, and let $(h_k) \subseteq \Ocal_{\Pcal}(W)$ and $(F_m) \subseteq B_{L^1([0,1], X)^*}$ have both iterated limits. Since $J \circ U_{\Phi_0}$ has lower bound $a$, extend $\widetilde{F}_m(J(U_{\Phi_0}(h))) := F_m(h)$ by Hahn--Banach to $H_m \in Z^*$ with $\|H_m\|_{Z^*} \le 1/a$. Write $J(U_{\Phi_0}(h_k)) = g_k + r_k$ with $g_k \in N_0 G$ and $\|r_k\|_Z \le a\varepsilon$, and (by boundedness and diagonalization) pass to subsequences so all iterated limits of $H_m(g_k)$ and $H_m(r_k)$ exist. By Grothendieck's double-limit theorem~\cite{Gro1952}, $\lim_k \lim_m H_m(g_k) = \lim_m \lim_k H_m(g_k)$, whence
\[
  \left|\lim_k \lim_m F_m(h_k) - \lim_m \lim_k F_m(h_k)\right| = \left|\lim_k \lim_m H_m(r_k) - \lim_m \lim_k H_m(r_k)\right| \le 2 \cdot \frac{1}{a} \cdot a\varepsilon = 2\varepsilon. \qedhere
\]
\end{proof}

\section{Coupling Stability, Single-Marginal Blindness, and Landscape}\label{sec:thm5}

To eliminate the partition $\Pcal$ for independent sequences without Carath\'eodory or Borel-isomorphism black boxes, we first record an elementary measure-algebra CDF isomorphism.

\begin{lemma}[Elementary Measure-Algebra CDF Isomorphism]\label{lem:cdf}
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em,itemsep=2pt]
  \item For every Lebesgue measurable set $A \subseteq [0,1]$ with $\alpha := \lambda(A) > 0$, the cumulative distribution map $\psi_A(t) := \lambda(A \cap [0, t])$ ($t \in [0,1]$) induces a measure-preserving Boolean algebra isomorphism $\iota_A : \MALG([0, \alpha], \lambda) \xrightarrow{\sim} \MALG(A, \lambda|_A)$ via $\iota_A([E]) := [A \cap \psi_A^{-1}(E')]$ for any Borel representative $E' \in \Bcal([0,\alpha])$ of $[E]$.
  \item Consequently, for any finite measurable partitions $[0,1] = \bigsqcup_{j=0}^q A_j = \bigsqcup_{j=0}^q B_j$ with $\lambda(A_j) = \lambda(B_j)$ for all $j$, there exists $\Theta \in \Galg(\lambda)$ with $\Theta([A_j]) = [B_j]$ for all $0 \le j \le q$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{(1)} The map $\psi_A : [0,1] \to [0,\alpha]$ is continuous and non-decreasing with $\psi_A(0)=0$, $\psi_A(1)=\alpha$. For $s \in [0,\alpha]$, put $\phi_A(s) := \inf\{t \in [0,1] : \psi_A(t) \ge s\}$. By continuity, $\psi_A(\phi_A(s)) = s$ and $\psi_A(t) < s \iff t < \phi_A(s)$, so $\psi_A^{-1}([0,s)) = [0,\phi_A(s))$ and $\lambda(A \cap \psi_A^{-1}([0,s))) = \psi_A(\phi_A(s)) = s = \lambda([0,s))$. By Dynkin's $\pi$-$\lambda$ theorem, $\lambda(A \cap \psi_A^{-1}(E')) = \lambda(E')$ for all $E' \in \Bcal([0,\alpha])$. Since every Lebesgue measurable set agrees mod~$0$ with a Borel set, $\iota_A([E]) := [A \cap \psi_A^{-1}(E')]$ is a well-defined, injective, measure-preserving Boolean homomorphism (a $\rho$-isometry). For surjectivity: given $a \in [0,1]$ and $s_a := \psi_A(a)$, every $t \in D_a := \psi_A^{-1}([0, s_a]) \setminus [0,a)$ lies in $[a, t^*]$ where $t^* := \sup\{u : \psi_A(u) = s_a\}$, so $\lambda(A \cap D_a) \le \psi_A(t^*) - \psi_A(a) = 0$. Hence $[A \cap [0,a)] = \iota_A([[0,s_a]])$ for all $a \in [0,1]$. Since $\MALG([0,\alpha], \lambda)$ is $\rho$-complete and $\iota_A$ is a $\rho$-isometry, the image of $\iota_A$ is $\rho$-closed and contains a $\rho$-dense subalgebra of $\MALG(A, \lambda|_A)$, so $\iota_A$ is surjective.

\emph{(2)} Pasting $\iota_{B_j} \circ \iota_{A_j}^{-1} : \MALG(A_j, \lambda|_{A_j}) \xrightarrow{\sim} \MALG(B_j, \lambda|_{B_j})$ across $\{j : \lambda(A_j) > 0\}$ gives $\Theta \in \Galg(\lambda)$ with $\Theta([A_j]) = [B_j]$ for all $0 \le j \le q$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:coupling}]
Via binary expansions and a bijection $\N \xrightarrow{\sim} \N \times \N$, $(\Omega, \mu) \cong ([0,1], \lambda)$ mod~$0$, giving $L^1(\Omega, X) \cong L^1([0,1], X)$ isometrically. Let $J : L^1(\Omega, X) \hookrightarrow Z$ be an isomorphic embedding with $a\|y\|_{L^1} \le \|J y\|_Z \le b\|y\|_{L^1}$ ($0 < a \le b$) and strong generator $G \subseteq Z$.

Suppose some coupling $(h_n)$ of $(\mu_n)$ on $([0,1], \lambda)$ fails~(1) (resp.~(2)):
\begin{itemize}[leftmargin=2em,itemsep=2pt]
  \item In case~(1), by Rosenthal's $\ell^1$-theorem~\cite{Ros1974} (complex case: Dor~\cite{Dor1975}), pass to a strictly increasing subsequence $(n_j)$ (possible since any constant subsequence is weakly compact) with $\|\sum c_j h_{n_j}\|_{L^1} \ge \theta \sum |c_j|$ ($\theta > 0$), and put $\varepsilon := \theta/4$.
  \item In case~(2), by Grothendieck's double-limit criterion~\cite{Gro1952}, pass to a strictly increasing subsequence $(n_j)$ (again possible since constant subsequences are weakly compact) admitting $(F_m) \subseteq B_{L^1([0,1], X)^*}$ with $|\lim_j \lim_m F_m(h_{n_j}) - \lim_m \lim_j F_m(h_{n_j})| = \gamma_0 > 0$, and put $\varepsilon := \gamma_0/8$.
\end{itemize}
Restricting to the subproduct $\Omega' := \prod_{j=1}^\infty ([0,1], \lambda)$ embeds $L^1(\Omega', X) \hookrightarrow L^1(\Omega, X)$ isometrically while preserving $a, b$ and relative weak compactness of $\{f_{n_j}\}$; relabeling $(n_j)$ as $1, 2, \dots$ retains all hypotheses.

Applying the Baire-category step of Theorem~\ref{thm:master} on $(\Galg(\mu), d)$ to $W := \{f_n : n \ge 1\}$ with closed-ball radius $\frac{a\varepsilon}{4}$ yields $N_0 \in \N$, $\Phi_0 \in \Galg(\mu)$, $M_1, \dots, M_m \in \MALG(\mu)$, and $\delta > 0$ such that $V := V(\Phi_0; M_1, \dots, M_m; \delta) \subseteq A_{N_0}$, where $J(U_\Phi(f_n)) \in N_0 G + \frac{a\varepsilon}{2} B_Z$ for all $n \ge 1$ and $\Phi \in A_{N_0}$. Pick $M \in \N$ and cylinders $C_1, \dots, C_m$ depending only on $\Omega_{\le M} := \prod_{n=1}^M [0,1]$ with $\rho(M_i, [C_i]) < \delta/2$, and write $\Omega = \Omega_{\le M} \times \Omega_{\mathrm{tail}}$ ($\Omega_{\mathrm{tail}} := \prod_{n > M} [0,1]$, measure $\mu_{\mathrm{tail}}$, projection $\pi_{\mathrm{tail}}$).

\emph{Product-algebra lift.} For any $\Lambda \in \Galg(\mu_{\mathrm{tail}})$, refining finite disjoint unions of measurable rectangles $\bigsqcup_{i=1}^s (P_i \times B_i)$ onto a common partition of $\Omega_{\le M}$ shows via Fubini's theorem that $\Theta_0([\bigsqcup (P_i \times B_i)]) := [\bigsqcup (P_i \times \Lambda([B_i]))]$ is a well-defined $\rho$-isometric Boolean homomorphism on a $\rho$-dense subalgebra of $\MALG(\mu)$, extending uniquely to $\Theta := \id_{\MALG(\Omega_{\le M})} \otimes \Lambda \in \Galg(\mu)$. Then $\Theta([C_i]) = [C_i]$ (so $\Phi_0 \circ \Theta \in V \subseteq A_{N_0}$) and $U_\Theta(g \circ \pi_{\mathrm{tail}}) = (U_\Lambda g) \circ \pi_{\mathrm{tail}}$ for all $g \in L^1(\Omega_{\mathrm{tail}}, X)$.

Fix an explicit binary-expansion isomorphism $\beta : (\Omega_{\mathrm{tail}}, \mu_{\mathrm{tail}}) \xrightarrow{\sim} ([0,1], \lambda)$ mod~$0$, inducing the pullback isomorphism $\beta^* : \MALG(\lambda) \xrightarrow{\sim} \MALG(\mu_{\mathrm{tail}})$ via $\beta^*([E]) := [\beta^{-1}(E)]$. For each $k > M$, set $f_k^{\mathrm{tail}}(v) := \xi_k(v_k)$ and $\tilde{h}_k := h_k \circ \beta$ (modified on null sets to be Borel into the separable support $K_k \subseteq B_X$ of $\mu_k$). Put $\eta := \frac{a\varepsilon}{2b} > 0$. Cover $K_k$ by countably many disjoint Borel sets of diameter $< \eta/4$; retain finitely many $D_1, \dots, D_q$ ($\mu_k(D_j) > 0$) leaving $D_0 := B_X \setminus \bigcup_{j=1}^q D_j$ with $\mu_k(D_0) < \eta/4$, pick $x_j \in D_j$, and set
\[
  s_k := \sum_{j=1}^q \one_{(f_k^{\mathrm{tail}})^{-1}(D_j)} x_j, \qquad \tilde{s}_k := \sum_{j=1}^q \one_{\tilde{h}_k^{-1}(D_j)} x_j.
\]
Then $\|f_k^{\mathrm{tail}} - s_k\|_{L^1} \le \eta/2$ and $\|\tilde{h}_k - \tilde{s}_k\|_{L^1} \le \eta/2$. Since $\mu_{\mathrm{tail}}((f_k^{\mathrm{tail}})^{-1}(D_j)) = \mu_k(D_j) = \mu_{\mathrm{tail}}(\tilde{h}_k^{-1}(D_j))$ for all $0 \le j \le q$, Lemma~\ref{lem:cdf}(2) transported via $\beta^*$ provides $\Lambda_k \in \Galg(\mu_{\mathrm{tail}})$ with $U_{\Lambda_k}(s_k) = \tilde{s}_k$, whence
\[
  \|U_{\Lambda_k}(f_k^{\mathrm{tail}}) - \tilde{h}_k\|_{L^1(\Omega_{\mathrm{tail}}, X)} \le \|f_k^{\mathrm{tail}} - s_k\|_{L^1} + \|\tilde{s}_k - \tilde{h}_k\|_{L^1} \le \eta = \frac{a\varepsilon}{2b}.
\]
Set $\Theta_k := \id \otimes \Lambda_k$, $\Phi_k := \Phi_0 \circ \Theta_k \in A_{N_0}$, and define the linear isometry $T : L^1([0,1], X) \hookrightarrow L^1(\Omega, X)$ by $T(h) := U_{\Phi_0}((h \circ \beta) \circ \pi_{\mathrm{tail}})$, putting $\widehat{h}_k := T(h_k)$. Then $\|U_{\Phi_k}(f_k) - \widehat{h}_k\|_{L^1} \le \frac{a\varepsilon}{2b}$, so $\|J(U_{\Phi_k}(f_k)) - J(\widehat{h}_k)\|_Z \le \frac{a\varepsilon}{2}$, giving
\[
  J(\widehat{h}_k) \in N_0 G + a\varepsilon B_Z \qquad (\forall\, k > M).
\]
Repeating the closing arguments of Theorem~\ref{thm:master}(1) (resp.\ Theorem~\ref{thm:master}(2)) on $J \circ T$ yields $\theta \le \varepsilon = \theta/4$ (resp.\ $\gamma_0 \le 2\varepsilon = \gamma_0/4$), a contradiction.
\end{proof}

The following proposition demonstrates that the obstruction detected by Theorem~\ref{thm:coupling} cannot be seen from single-marginal weak-star behavior alone; Figure~\ref{fig:coupling} illustrates this contrast.

\begin{proposition}[Single-Marginal Weak-Star Blindness]\label{prop:blindness}
For every $1 \le p < \infty$, let $\mu_n := 2^{-n} \sum_{\sigma \in \{0,1\}^n} \delta_{e^*_\sigma}$ be the marginal law of $f_n(\omega) = e^*_{P_n(\omega)}$ on $B_{E_p^*} \subseteq B_{E_p^{***}}$. Then $\mu_n \xrightarrow{w^*} \delta_0$ as $n \to \infty$ in the space $\Prob((B_{E_p^{***}}, w^*))$ of Radon probability measures equipped with the $C((B_{E_p^{***}}, w^*))$-weak-star topology.
\end{proposition}

\begin{proof}
Fix $\psi \in E_p^{**}$ and $\varepsilon > 0$, with dual exponent $q \in (1,\infty]$ ($q = \infty$ if $p = 1$). For any scalars $(a_\sigma)_{|\sigma|=n}$, we have $\|\sum_{|\sigma|=n} a_\sigma e_\sigma\|_{E_p} = (\sum_{|\sigma|=n} |a_\sigma|^p)^{1/p}$ (at every level $m \le n$ and every $\alpha \in \{0,1\}^m$, $\max_{\sigma \succeq \alpha} |a_\sigma|^p \le \sum_{\sigma \succeq \alpha} |a_\sigma|^p$, with equality at $m = n$ and $0$ for $m > n$), and the level-$n$ coordinate projection $Q_n$ on $E_p$ satisfies $\|Q_n\| = 1$. Hence for every $(b_\sigma)_{|\sigma|=n}$,
\[
  \left\|\sum_{|\sigma|=n} b_\sigma e^*_\sigma\right\|_{E_p^*} = \sup_{\|x\|_{E_p} \le 1} \left|\sum_{|\sigma|=n} b_\sigma x(\sigma)\right| = \sup_{\|a\|_{\ell^p} \le 1} \left|\sum_{|\sigma|=n} b_\sigma a_\sigma\right| = \|b\|_{\ell^q(\{0,1\}^n)}.
\]
By $(\ell^q(\{0,1\}^n))^* = \ell^p(\{0,1\}^n)$ (including $(\ell^\infty)^* = \ell^1$ on finite sets),
\[
  \left(\sum_{|\sigma|=n} |\psi(e^*_\sigma)|^p\right)^{1/p} = \sup_{\|b\|_{\ell^q} \le 1} \left|\psi\!\left(\sum_{|\sigma|=n} b_\sigma e^*_\sigma\right)\right| \le \|\psi\|_{E_p^{**}}.
\]
Markov's inequality yields
\[
  \mu_n\bigl(\{x^{***} \in B_{E_p^{***}} : |\langle x^{***}, \psi\rangle| \ge \varepsilon\}\bigr) \le \frac{1}{\varepsilon^p 2^n} \sum_{|\sigma|=n} |\psi(e^*_\sigma)|^p \le \frac{\|\psi\|_{E_p^{**}}^p}{\varepsilon^p 2^n} \xrightarrow{n \to \infty} 0.
\]
Since finite intersections of subbasic $w^*$-neighborhoods $\{|\langle x^{***}, \psi_j\rangle| < \varepsilon\}$ form a neighborhood base of $0$ in the compact Hausdorff space $(B_{E_p^{***}}, w^*)$, every basic $w^*$-neighborhood $U$ of $0$ satisfies $\mu_n(B_{E_p^{***}} \setminus U) \to 0$ by a finite union bound. For any $\varphi \in C((B_{E_p^{***}}, w^*))$ and $\eta > 0$, choosing $U$ so that $|\varphi(x^{***}) - \varphi(0)| < \eta$ on $U$ gives $|\int \varphi\, d\mu_n - \varphi(0)| \le \eta + 2\|\varphi\|_\infty \mu_n(B_{E_p^{***}} \setminus U) \to \eta$; hence $\mu_n \xrightarrow{w^*} \delta_0$.
\end{proof}

\begin{figure}[t]
\centering
\resizebox{\textwidth}{!}{%
\begin{tikzpicture}[>=Stealth, font=\small]
  \begin{scope}[shift={(-4.35, 0)}]
    \draw[thick, inkDark, rounded corners=3pt] (-3.75, -0.35) rectangle (3.75, 4.65);
    \node[font=\bfseries\small, inkDark] at (0, 4.25) {Same Marginals $\mu_n$, Opposite Joint Laws};

    \draw[priorGreenBorder, very thick, fill=priorGreen!65, rounded corners=3pt] (-3.50, 2.55) rectangle (3.50, 3.70);
    \node[font=\footnotesize\bfseries, text=green!45!black] at (0, 3.35) {Independent Product $\bigotimes_{n=1}^\infty \mu_n$};
    \node[font=\scriptsize, inkDark] at (0, 2.88) {$f_n(\omega) = e^*_{P_n(\omega)}$: weakly null, rel.\ weakly compact};

    \draw[newRed, very thick, fill=newRed!15, rounded corners=3pt] (-3.50, 0.25) rectangle (3.50, 1.40);
    \node[font=\footnotesize\bfseries, text=newRed] at (0, 1.05) {Aligned Joint Coupling $(h_n)$};
    \node[font=\scriptsize, inkDark] at (0, 0.58) {Same $\mu_n$, $\ell^1$-basis: not cond.\ weakly compact};

    \draw[->, very thick, accentBlue] (0, 2.50) -- (0, 1.45);
    \node[font=\scriptsize\bfseries, text=accentBlue, align=left, anchor=west] at (0.16, 1.98)
      {CDF lift $\iota_A$\\(Lemma~\ref{lem:cdf})};
    \node[font=\scriptsize, text=inkDark, align=right, anchor=east] at (-0.16, 1.98)
      {SCWCG/SWCG forbids\\this split (Thm.~\ref{thm:coupling})};
  \end{scope}

  \begin{scope}[shift={(4.35, 0)}]
    \draw[thick, inkDark, rounded corners=3pt] (-3.75, -0.35) rectangle (3.75, 4.65);
    \node[font=\bfseries\small, inkDark] at (0, 4.25) {Single-Marginal $w^*$-Blindness (Prop.~\ref{prop:blindness})};

    \draw[->, thick, inkDark] (-2.95, 0.72) -- (3.15, 0.72) node[right, font=\scriptsize] {$n$};
    \draw[->, thick, inkDark] (-2.95, 0.72) -- (-2.95, 3.62);
    \node[font=\scriptsize, anchor=west] at (-2.80, 3.62) {$\mu_n(|\langle\cdot,\psi\rangle|\ge\varepsilon)$};

    \draw[accentBlue, line width=2pt, domain=-2.20:2.75, samples=60]
      plot (\x, {0.72 + 2.32*pow(2, -((\x+2.20)/1.10))});
    \foreach \n/\x/\y in {1/-2.20/3.04, 2/-1.10/1.88, 3/0.00/1.30, 4/1.10/1.01, 5/2.20/0.865} {
      \draw[inkDark] (\x, 0.72) -- (\x, 0.62);
      \fill[accentBlue] (\x, \y) circle (2.6pt);
      \node[font=\scriptsize, anchor=north] at (\x, 0.60) {\n};
    }
    \node[font=\scriptsize\bfseries, text=accentBlue, align=left] at (1.42, 2.55)
      {$\le \dfrac{\|\psi\|_{E_p^{**}}^p}{\varepsilon^p \, 2^n} \xrightarrow{n \to \infty} 0$\\[4pt]$\mu_n \xrightarrow{w^*} \delta_0$ in $\Prob((B_{E_p^{***}}, w^*))$};
    \node[font=\scriptsize, text=inkDark] at (0.05, -0.05) {Obstruction is genuinely multi-marginal};
  \end{scope}
\end{tikzpicture}%
}
\caption{\textbf{Left:} Under SCWCG (resp.\ SWCG) embeddability, Theorem~\ref{thm:coupling} transfers conditional (resp.\ relative) weak compactness from the independent product to every joint coupling via the elementary CDF isomorphism (Lemma~\ref{lem:cdf}). \textbf{Right:} Yet each individual marginal $\mu_n$ collapses exponentially fast (with tail bound halving per level $n$) to $\delta_0$ in $\Prob((B_{E_p^{***}}, w^*))$ (Proposition~\ref{prop:blindness}), proving the obstruction is strictly multi-marginal.}
\label{fig:coupling}
\end{figure}

Combining Proposition~\ref{prop:suff} in Appendix~\ref{app:suff} (Rodr\'iguez's sufficiency~\cite{Rod2015,Rod2017} over both $\R$ and $\C$: $X$ SWCG with property $(\delta\mathcal{S}_\lambda)$ implies $L^1(\mu, X)$ is SWCG for every $\sigma$-finite $\mu$) with Theorems~\ref{thm:nonembed}--\ref{thm:coupling} produces the complete structural implication hierarchy in Figure~\ref{fig:landscape}.

\begin{figure}[t]
\centering
\resizebox{\textwidth}{!}{%
\begin{tikzpicture}[>=Stealth, font=\scriptsize,
  box/.style={draw=inkDark, thick, rounded corners=3pt, align=center, minimum height=0.92cm, inner sep=5pt}]
  \node[font=\bfseries\small, inkDark] at (0.35, 3.05)
    {Structural Implication Diagram (for any Banach space $X$ over $\R$ or $\C$)};

  \node[box, fill=priorGreen] (n1) at (-6.9, 1.05) {$X$ SWCG $+$ $(\delta\mathcal{S}_\lambda)$\\(reflexive, $L^1(\nu)$, $\ell^1(\T)$)};
  \node[box, fill=white] (n2) at (-2.7, 1.05) {$L^1([0,1], X)$\\is SWCG};
  \node[box, fill=white] (n3) at (0.45, 1.05) {$L^1([0,1], X)$\\$\hookrightarrow$ SWCG};
  \node[box, fill=white] (n4) at (3.95, 1.05) {$L^1([0,1], X)$\\$\hookrightarrow$ SCWCG};
  \node[box, fill=newRed!15, draw=newRed] (n5) at (8.45, 1.05) {$\Pcal$-Rearrangement\\\& Coupling Stability};

  \draw[->, very thick, inkDark] (n1) -- node[above, font=\scriptsize] {Prop.~\ref{prop:suff}} (n2);
  \draw[->, very thick, inkDark] (n2) -- (n3);
  \draw[->, very thick, inkDark] (n3) -- node[above, font=\scriptsize] {Cor.~\ref{cor:wsc}} (n4);
  \draw[->, very thick, newRed] (n4) -- node[above, font=\scriptsize, text=newRed] {Thms.~\ref{thm:master}--\ref{thm:coupling}} (n5);

  \draw[->, very thick, dashed, openBorder] (n2.north) .. controls (-3.5, 2.25) and (-5.9, 2.25) ..
    node[above, font=\scriptsize\bfseries, text=openBorder] {Open? (Conjecture~\ref{conj:swcg})} (n1.north);

  \node[font=\scriptsize, text=newRed, align=center] at (5.8, -0.25)
    {Fails for $X = E_p^*$ ($1 \le p < \infty$, $\R/\C$):\\$E_p^*$ is SWCG, yet $L^1([0,1], E_p^*)$ violates Thms.~\ref{thm:master}--\ref{thm:coupling}};
  \node[font=\scriptsize, text=inkDark, align=center] at (-4.2, -0.25)
    {For SCWCG without WSC: $L^1([0,1], c_0)$ is SCWCG~\cite{LR2016}\\while $c_0$ fails $(\delta\mathcal{S}_\lambda)$~\cite{BH1983}};
\end{tikzpicture}%
}
\caption{Structural implication diagram organizing sufficient and necessary conditions for SWCG/SCWCG stability of $L^1([0,1], X)$. Solid arrows denote proved implications; the dashed arrow marks the remaining open characterization problem (Conjecture~\ref{conj:swcg}).}
\label{fig:landscape}
\end{figure}

\section{Discussion}\label{sec:discussion}

\paragraph{Diagonal escape versus measure-algebra Baire category.}
Ma~Yicen's recent proof~\cite{Ma2026} settles the real $p = 2$ probability case by a direct diagonal-escape argument on $L^1([0,1], E_2^*)$, showing it fails property $KM_w$ and hence embeds into no SCWCG space. We emphasize transparently that once our self-contained Lemmas~\ref{lem:c0}--\ref{lem:weaknull} are supplied, Ma~Yicen's diagonal-escape construction could likewise be adapted to $E_p^*$ for all $1 \le p < \infty$ (and to complex scalars via realification). What our measure-algebra Baire-category approach contributes independently is a conceptual, symmetry-driven obstruction theory for \emph{arbitrary} Banach spaces $X$ (Theorems~\ref{thm:master} and~\ref{thm:coupling}) together with the sharp multi-marginal mechanism illuminated by Proposition~\ref{prop:blindness}.

\paragraph{Sharp phase transition between $p = 1$ and $p = \infty$.}
The endpoint $p = 1$ is particularly striking: $E_1$ contains isometric copies of $\ell^1_{2^n}$ at every finite tree level $n$, yet Lemma~\ref{lem:c0} yields separability and the Schur property of $E_1^*$ via Lemma~\ref{lem:schur} (which in turn excludes any infinite copy of $\ell^1$ in $E_1$). Thus SWCG stability of $L^1(\mu, E_p^*)$ fails uniformly all the way down to $p = 1$ and flips only at the degenerate endpoint $p = \infty$, where $E_\infty^* = \ell^1(\T)$ collapses to an $\ell^1$-sum.

\paragraph{Open characterization frontier.}
Motivated by Theorem~\ref{thm:master} and the fact that dropping WSC breaks the SCWCG analogue (for $X = c_0$, Lajara and Rodr\'iguez~\cite[Ex.~3.5(ii)]{LR2016} proved $L^1([0,1], c_0)$ is SCWCG even though $c_0$ fails $(\delta\mathcal{S}_\lambda)$~\cite[Prop.~4.1]{BH1983}), we suspect that in the SWCG regime property $(\delta\mathcal{S}_\lambda)$ is both necessary and sufficient:

\begin{conjecture}[SWCG Characterization Frontier]\label{conj:swcg}
Let $X$ be an SWCG Banach space over $\K \in \{\R, \C\}$. If $L^1([0,1], X)$ is SWCG (or embeds isomorphically into an SWCG space), then $X$ has property $(\delta\mathcal{S}_\lambda)$.
\end{conjecture}

By Theorem~\ref{thm:master}(2), Conjecture~\ref{conj:swcg} would follow affirmatively if every relatively weakly compact subset $W \subseteq L^1([0,1], X)$ whose finite-partition rearrangement orbits obey the uniform Grothendieck double-limit bound of Theorem~\ref{thm:master}(2) for every $\varepsilon > 0$ must be a $\delta\mathcal{S}$-set.

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, steered by the author in a continuous critical dialogue, variously with Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author takes full responsibility for the paper.

\appendix
\section{Concise Proofs of Supporting Classical Criteria}\label{app:classical}

To keep the paper largely self-contained over both $\R$ and $\C$, we record concise proofs of the three classical supporting criteria invoked in Theorems~\ref{thm:dichotomy}--\ref{thm:corollaries} and Figure~\ref{fig:landscape}.

\subsection{Purely Atomic \texorpdfstring{$\sigma$}{sigma}-Finite Stability (Schl\"uchtermann--Wheeler 1988, Prop.~2.9)}\label{app:atomic}

\begin{proposition}\label{prop:atomic}
Let $(\Omega, \Sigma, \mu)$ be a purely atomic $\sigma$-finite positive measure space and let $X$ be any SWCG Banach space over $\K \in \{\R, \C\}$. Then $L^1(\mu, X)$ is SWCG.
\end{proposition}

\begin{proof}
Let $G_0 \subseteq B_X$ be an absolutely convex weakly compact strong generator of $X$ (via Krein--\v{S}mulian and rescaling). The atoms of $\mu$ (mod null sets) form an at most countable family $\{A_i : i \in I\}$ ($I \subseteq \N$, $0 < \mu(A_i) < \infty$) covering $\Omega$ a.e. Every $f \in L^1(\mu, X)$ is constant a.e.\ on each $A_i$, say $f|_{A_i} = x_i$, giving a surjective linear isometry $L^1(\mu, X) \xrightarrow{\sim} \ell^1(I, X)$, $f \mapsto (\mu(A_i) x_i)_{i \in I}$. Finite $I$ is trivial; assume $I = \N$ and put $G := \{y = (y_i)_{i=1}^\infty \in \ell^1(\N, X) : y_i \in 2^{-i} G_0\ \forall i\}$.

By Tychonoff's theorem, $\Pi := \prod_{i=1}^\infty (2^{-i} G_0)$ is compact in the product of weak topologies. Every $\varphi \in \ell^1(\N, X)^*$ is given by $(x_i^*) \in \ell^\infty(\N, X^*)$ ($\sup_i \|x_i^*\| = \|\varphi\| =: M$); picking $N$ with $M 2^{-N+1} < \varepsilon/2$ shows $\Pi \to (\ell^1(\N, X), w)$ is continuous, so $G$ is weakly compact. Next, for any weakly compact $K \subseteq \ell^1(\N, X)$, we claim $\lim_{N \to \infty} \sup_{y \in K} \sum_{i > N} \|y_i\|_X = 0$. Otherwise, choose $\eta > 0$, $(y^{(k)}) \subseteq K$, and $N_k \to \infty$ with $\sum_{i > N_k} \|y^{(k)}_i\| > \eta$. By Eberlein--\v{S}mulian, pass to a subsequence with $y^{(k)} \xrightarrow{w} y \in K$; for $z^{(k)} := y^{(k)} - y \xrightarrow{w} 0$ and large $k$, $\sum_{i > N_k} \|z^{(k)}_i\| > \eta/2$. Inductively pick $k_1 < k_2 < \cdots$, $0 = M_0 < M_1 < M_2 < \cdots$, and $(x_i^*) \subseteq B_{X^*}$ so that $N_{k_j} \ge M_{j-1}$, $\sum_{i=1}^{M_{j-1}} |\langle x_i^*, z^{(k_j)}_i\rangle| < \eta/8$, $\sum_{i > M_j} \|z^{(k_j)}_i\| < \eta/8$, and $\langle x_i^*, z^{(k_j)}_i\rangle = \|z^{(k_j)}_i\|$ for $i \in (M_{j-1}, M_j]$. Then $\varphi := (x_i^*) \in B_{\ell^1(\N, X)^*}$ satisfies $\Re\langle \varphi, z^{(k_j)}\rangle > \frac{3\eta}{8} - \frac{\eta}{8} - \frac{\eta}{8} = \frac{\eta}{8}$, contradicting $z^{(k_j)} \xrightarrow{w} 0$.

Finally, given weakly compact $K \subseteq \ell^1(\N, X)$ and $\varepsilon > 0$, pick $N$ with $\sup_{y \in K} \sum_{i > N} \|y_i\| \le \varepsilon/2$. For each $1 \le i \le N$, $\pi_i(K)$ is weakly compact in $X$, so $\pi_i(K) \subseteq m_i G_0 + \frac{\varepsilon}{2N} B_X$ for some $m_i \in \N$. Setting $M := \max_{1 \le i \le N} (2^i m_i)$ yields $K \subseteq M G + \varepsilon B_{\ell^1(\N, X)}$.
\end{proof}

\subsection{Mackey-Dual Criterion and \texorpdfstring{$\mathrm{SWCG} \implies \mathrm{WSC} + \mathrm{SCWCG}$}{SWCG implies WSC and SCWCG}}\label{app:mackey}

Recall that the Mackey topology $\tau(Y^*, Y)$ on $Y^*$ is the topology of uniform convergence on all absolutely convex weakly compact subsets of $Y$.

\begin{proposition}[Schl\"uchtermann--Wheeler~\cite{SW1988}, Thm.~2.1]\label{prop:mackey}
For every Banach space $Y$ over $\K \in \{\R, \C\}$, the following are equivalent: \textup{(1)} $Y$ is SWCG; \textup{(2)} $(B_{Y^*}, \tau(Y^*, Y))$ is metrizable; \textup{(3)} $(B_{Y^*}, \tau(Y^*, Y))$ is first-countable at $0$.
\end{proposition}

\begin{proof}
$\textup{(1)} \implies \textup{(2)}$: Let $G \subseteq Y$ be an absolutely convex weakly compact strong generator. Since $Y = \overline{\spn}(G)$, $d_G(y_1^*, y_2^*) := \sup_{y \in G} |\langle y_1^* - y_2^*, y\rangle|$ is a $\tau(Y^*, Y)$-continuous metric on $B_{Y^*}$. Given $y_0^* \in B_{Y^*}$, absolutely convex weakly compact $K \subseteq Y$, and $\varepsilon > 0$, choose $n$ with $K \subseteq n G + \frac{\varepsilon}{4} B_Y$; then $d_G(y^*, y_0^*) < \frac{\varepsilon}{2n}$ implies $\sup_{y \in K} |\langle y^* - y_0^*, y\rangle| < \varepsilon$, so $d_G$ metrizes $(B_{Y^*}, \tau(Y^*, Y))$.

$\textup{(2)} \implies \textup{(3)}$ is trivial. For $\textup{(3)} \implies \textup{(1)}$, take a countable $\tau(Y^*, Y)$-neighborhood base at $0$ in $B_{Y^*}$ of the form $V_n = \{y^* \in B_{Y^*} : \sup_{y \in K_n} |\langle y^*, y\rangle| \le \varepsilon_n\}$ with absolutely convex weakly compact $K_n \subseteq Y$. Set $M_n := \sup_{y \in K_n} \|y\| + 1$ and $\widetilde{K}_n := 2^{-n} M_n^{-1} K_n \subseteq 2^{-n} B_Y$; by Grothendieck's criterion~\cite{Gro1952} and Krein--\v{S}mulian, $G := \overline{\aco}(\bigcup_{n=1}^\infty \widetilde{K}_n) \subseteq B_Y$ is weakly compact. Given absolutely convex weakly compact $K \subseteq Y$ and $\varepsilon > 0$, some $V_n \subseteq \{y^* \in B_{Y^*} : \sup_{y \in K} |\langle y^*, y\rangle| \le \varepsilon\}$. By homogeneity, for all $y^* \in Y^*$,
\[
  \sup_{y \in K} |\langle y^*, y\rangle| \le \varepsilon \|y^*\| + \frac{\varepsilon}{\varepsilon_n} \sup_{y \in K_n} |\langle y^*, y\rangle| = \sup_{z \in C} |\langle y^*, z\rangle|, \qquad C := \frac{\varepsilon}{\varepsilon_n} K_n + \varepsilon B_Y.
\]
Since $C$ is balanced, convex, and weakly closed, Hahn--Banach separation gives $K \subseteq C \subseteq N G + \varepsilon B_Y$ for $N \ge \varepsilon \varepsilon_n^{-1} 2^n M_n$.
\end{proof}

\begin{corollary}[Schl\"uchtermann--Wheeler~\cite{SW1988}, Thm.~2.5]\label{cor:wsc}
Every SWCG Banach space $Y$ over $\K \in \{\R, \C\}$ is weakly sequentially complete (WSC) and SCWCG.
\end{corollary}

\begin{proof}
Let $(y_k)$ be weakly Cauchy in $Y$, with $w^*$-limit $y^{**} \in Y^{**}$. If $y^{**}|_{B_{Y^*}}$ were not $\tau(Y^*, Y)$-continuous at $0$, Proposition~\ref{prop:mackey} would give $\delta > 0$ and $(y_m^*) \subseteq B_{Y^*}$ with $y_m^* \to 0$ in $\tau(Y^*, Y)$ and $|y^{**}(y_m^*)| \ge \delta$. Inductively pick $1 \le k_1 < l_1 < k_2 < l_2 < \cdots$ and $m_1 < m_2 < \cdots$ as follows: starting with $k_1 := 1$ (and $k_{j+1} := l_j + 1$), given $k_j$ choose $m_j > m_{j-1}$ with $|\langle y_{m_j}^*, y_{k_j}\rangle| < \delta/4$ (since $y_m^* \to 0$ pointwise on $Y$), and then choose $l_j > k_j$ with $|\langle y_{m_j}^*, y_{l_j}\rangle| \ge 3\delta/4$ (since $\lim_l \langle y_{m_j}^*, y_l\rangle = y^{**}(y_{m_j}^*)$). Then $z_j := y_{l_j} - y_{k_j} \xrightarrow{w} 0$ (so $K_0 := \{z_j\} \cup \{0\}$ is weakly compact), yet $|\langle y_{m_j}^*, z_j\rangle| \ge \delta/2$, contradicting $y_{m_j}^* \to 0$ uniformly on $\overline{\aco}(K_0)$.

Given $\varepsilon > 0$, $\tau(Y^*, Y)$-continuity at $0$ on $B_{Y^*}$ yields an absolutely convex weakly compact $K \subseteq Y$ and $\eta > 0$ such that $|y^{**}(y^*)| \le \varepsilon \|y^*\| + \frac{\varepsilon}{\eta}\sup_{y \in K} |\langle y^*, y\rangle|$ for all $y^* \in Y^*$. Since $C := \frac{\varepsilon}{\eta} K + \varepsilon B_{Y^{**}}$ is balanced, convex, and $w^*$-compact, Hahn--Banach separation in $(Y^{**}, w^*)$ gives $y^{**} \in C \subseteq Y + \varepsilon B_{Y^{**}}$. Letting $\varepsilon \to 0$ yields $y^{**} \in Y$, so $Y$ is WSC. In a WSC space every conditionally weakly compact set is relatively weakly compact by Eberlein--\v{S}mulian, so $Y$ is also SCWCG.
\end{proof}

\subsection{Measurable-Selection-Free Proof of \texorpdfstring{$(\delta\mathcal{S}_\lambda)$}{(delta S-lambda)} Sufficiency}\label{app:suff}

Recall~\cite[Def.~1.5]{Rod2017} that $X$ has \emph{property $(\delta\mathcal{S}_\lambda)$} if every relatively weakly compact subset $K \subseteq L^1([0,1], X)$ is uniformly integrable and for every $\delta > 0$ admits a weakly compact $W \subseteq X$ with $\lambda(f^{-1}(W)) \ge 1 - \delta$ for all $f \in K$.

\begin{proposition}[Rodr\'iguez~\cite{Rod2015,Rod2017}]\label{prop:suff}
If $X$ is SWCG over $\K \in \{\R, \C\}$ and has property $(\delta\mathcal{S}_\lambda)$, then $L^1(\mu, X)$ is SWCG for every $\sigma$-finite positive measure $\mu$.
\end{proposition}

\begin{proof}
Since weak compactness, strong generation, $\delta\mathcal{S}$-sets, and $L^1(\mu, X)$ norms depend only on the underlying real Banach space (via $\Re : X^*_{\C} \xrightarrow{\sim} X^*_{\R}$), the real-scalar results of Diestel~\cite{Die1977} and Rodr\'iguez~\cite[Cor.~2.7]{Rod2017} apply verbatim over $\C$. Purely atomic $\mu$ is covered by Proposition~\ref{prop:atomic}. Otherwise pass to an equivalent non-purely-atomic probability measure $\nu = w\, d\mu$ as in Section~\ref{sec:thm3}. Let $G_0 \subseteq X$ be an absolutely convex weakly compact strong generator of $X$; by Diestel~\cite[Thm.~1]{Die1977}, $L(G_0) := \{g \in L^1(\nu, X) : g(\omega) \in G_0\ \text{a.e.}\}$ is weakly compact in $L^1(\nu, X)$.

Fix relatively weakly compact $K \subseteq L^1(\nu, X)$ and $\varepsilon > 0$. By uniform integrability, choose $\delta > 0$ with $\sup_{f \in K} \int_E \|f\|_X\, d\nu \le \varepsilon/2$ whenever $\nu(E) \le \delta$. By~\cite[Cor.~2.7]{Rod2017}, pick weakly compact $W \subseteq X$ with $\nu(f^{-1}(W)) \ge 1 - \delta$ for all $f \in K$, and choose $n \in \N$ with $W \subseteq n G_0 + \frac{\varepsilon}{4} B_X$. For each $f \in K$, fix a $\Sigma$-to-Borel representative valued in a separable closed subspace $X_f \subseteq X$ (since weakly compact $W$ is weakly closed, hence norm-closed, $W \cap X_f$ is Borel in $X_f$ and thus $A := f^{-1}(W) \in \Sigma$). Covering $f(A) \subseteq X_f$ by countably many disjoint Borel sets $U_i$ of diameter $\le \varepsilon/8$ meeting $f(A)$, picking $x_i \in U_i \cap f(A) \subseteq W$, and retaining finitely many $A_i := A \cap f^{-1}(U_i) \in \Sigma$ so $\int_{A \setminus \bigcup_{i=1}^m A_i} \|f\|_X\, d\nu \le \varepsilon/8$ yields a simple $s = \sum_{i=1}^m \one_{A_i} x_i$ with $\int_A \|f - s\|_X\, d\nu \le \varepsilon/4$. Choosing $y_i \in n G_0$ with $\|x_i - y_i\|_X \le \varepsilon/4$ and putting $g := \sum_{i=1}^m \one_{A_i} y_i \in n L(G_0)$ gives $\|f - g\|_{L^1(\nu, X)} \le \frac{\varepsilon}{2} + \frac{\varepsilon}{4} + \frac{\varepsilon}{4} = \varepsilon$. Hence $K \subseteq n L(G_0) + \varepsilon B_{L^1(\nu, X)}$.
\end{proof}

\end{document}